\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage{lmodern}\usepackage[sc]{mathpazo}
\usepackage[a4paper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,tikz-cd,enumitem,booktabs,longtable,microtype,fancyhdr,titlesec,array}
\usepackage[most]{tcolorbox}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\definecolor{ink}{HTML}{1F4E5F}\definecolor{warn}{HTML}{8A3B12}
\hypersetup{pdftitle={Reading Grothendieck's Buffalo Lectures on Topoi},pdfsubject={A mathematical introduction to the 1973 lectures}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{0.7em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.6em}{}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}\newtheorem{example}[theorem]{Example}\newtheorem{exercise}[theorem]{Exercise}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}\newtheorem*{remark*}{Remark}
\newtcolorbox{guide}[1][Where to listen]{enhanced,breakable,colback=ink!5,colframe=ink,boxrule=0pt,leftrule=2.5pt,arc=0pt,title={#1},coltitle=ink,colbacktitle=ink!5,fonttitle=\bfseries,before skip=12pt,after skip=12pt}
\newtcolorbox{caution}[1][Correction]{enhanced,breakable,colback=warn!5,colframe=warn,boxrule=0pt,leftrule=2.5pt,arc=0pt,title={#1},coltitle=warn,colbacktitle=warn!5,fonttitle=\bfseries,before skip=12pt,after skip=12pt}
\newcommand{\ts}[2]{{\small[\textsc{#1}, \mbox{#2}]}}
\newcommand{\Set}{\mathbf{Set}}\newcommand{\Fin}{\mathbf{FinSet}}\newcommand{\Cat}{\mathbf{Cat}}\newcommand{\Grp}{\mathbf{Grp}}
\newcommand{\Sh}{\operatorname{Sh}}\newcommand{\Top}{\operatorname{Top}}\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\sHom}{\underline{\operatorname{Hom}}}
\newcommand{\Aut}{\operatorname{Aut}}\newcommand{\id}{\mathrm{id}}\newcommand{\op}{^{\mathrm{op}}}\newcommand{\cO}{\mathcal O}
\newcommand{\cE}{\mathcal E}\newcommand{\cF}{\mathcal F}\newcommand{\cC}{\mathcal C}\newcommand{\cS}{\mathcal S}\newcommand{\cR}{\mathcal R}\newcommand{\hC}{\widehat{\cC}}
\newcommand{\Z}{\mathbb Z}\newcommand{\N}{\mathbb N}\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\DeclareMathOperator*{\colim}{colim}\DeclareMathOperator{\coker}{coker}\DeclareMathOperator{\Ker}{Ker}\DeclareMathOperator{\Pro}{Pro}\DeclareMathOperator{\Ind}{Ind}\DeclareMathOperator{\Spec}{Spec}\DeclareMathOperator{\Lex}{Lex}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\Homtop}{\underline{\operatorname{Homtop}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks\emergencystretch=1.5em
\begin{document}
\begin{titlepage}\thispagestyle{empty}\vspace*{0.2cm}
\noindent{\color{ink}\rule{\textwidth}{1.2pt}}\\[14pt]
{\Huge\bfseries\color{ink} Reading Grothendieck's\\[8pt] Buffalo Lectures on Topoi\par}\vspace{14pt}
{\Large A mathematical introduction and commentary\par}\vspace{10pt}
\noindent{\color{ink}\rule{\textwidth}{1.2pt}}
\vspace{0.5cm}

\noindent Companion to Alexander Grothendieck's lecture course at the State University of New York at Buffalo, 4 April to 12 July 1973, as transcribed by Mateo Carmona and others at the Centre for Grothendieckian Studies (draft of December 2026).

\vspace{0.6cm}
\begin{center}\begin{minipage}{0.88\textwidth}
\begin{center}\textbf{\color{ink}Abstract}\end{center}\vspace{2pt}
Between April and July 1973 Alexander Grothendieck gave thirteen sessions on topoi at Buffalo. They begin with sheaves on a topological space and end with the idea that a kind of algebraic structure and a generalised space are the same thing. This commentary is a mathematical introduction to those lectures, keyed to the recordings by timestamps. An opening chapter tells the whole story without technical vocabulary. The later sections develop sheaves, the definition and main examples of topoi, sites, the theory of algebraic structures that Grothendieck worked out in the seminar, and classifying topoi, with proofs or sketches of proofs and worked examples. Some topology and algebra is assumed, but no knowledge of sheaves. Several statements made in the lectures are corrected, and the possible axioms on a single object are classified completely. A closing guide gives a summary of each session, suggested routes through the recordings, and further reading. The recordings are on YouTube, starting with:\\ \url{https://youtu.be/URU5jgTvjhU}
\end{minipage}\end{center}

\vfill
\noindent\small The mathematics here has not been refereed. Section~\ref{sec:guide} explains which parts of the transcription were read closely and lists every place where this commentary departs from the lectures.

\vspace{0.5cm}
\begin{flushright}\normalsize\textbf{John Hessler}\\[2pt] Relic \{Code\} Lab\\[2pt] \href{mailto:jhessle1@jhu.edu}{jhessle1@jhu.edu}\end{flushright}
\end{titlepage}
\tableofcontents\newpage
\section*{A gentle introduction}\addcontentsline{toc}{section}{A gentle introduction}\markboth{A gentle introduction}{}

This introduction tells the story of the whole course without assuming any of its vocabulary. You need to know roughly what a continuous function is, and what it means for a shape to have a symmetry. Everything here is done again, properly, in the numbered sections that follow. If you are comfortable with sheaves and categories, you can go straight to Section~\ref{sec:start}. References such as \ts{18 May}{7:10} give the session and the timestamp printed in the transcription.

The plot is short. To understand a space, study all the things that can vary over it. Those things form a world that behaves almost exactly like the ordinary world of sets. Then turn this round: any world that behaves in that way deserves to be treated as a space, even if there are no points to be seen. Finally, kinds of algebraic structure turn out to be spaces of this new sort.

\subsection*{What do we know about a space?}\addcontentsline{toc}{subsection}{What do we know about a space?}

Think of the weather over France. Nobody ever measures the temperature \emph{at a point}. A thermometer responds to a small region around it. What we have in practice is information about regions: a map of the temperature over Brittany, another over Normandy. If the two maps agree where the regions overlap, we can put them together into one map of both.

Two operations are at work.
\begin{itemize}
\item \textbf{Restricting.} From information over a region we get information over any smaller region.
\item \textbf{Gluing.} Pieces of information over several regions that agree on the overlaps combine, in exactly one way, into information over the whole.
\end{itemize}

Any kind of information that can be restricted and glued in this way is called a \emph{sheaf}. The temperature is an example. So are the possible smooth functions on a region, or the solutions of a differential equation. What they share is that they are \emph{local}: to check that something is a solution, it is enough to check near each place.

Some things are not local. Consider ``bounded function''. On the real line, $f(x)=x$ is bounded on every small interval, and not bounded on the whole line. Pieces that each have the property glue to something that does not have it. So bounded functions do not form a sheaf.

\begin{center}
\begin{tikzpicture}[scale=1.0,>=stealth]
\draw[thick] (0,0)--(8,0) node[right] {\small space};
\draw[ink,line width=2.4pt,opacity=.45] (0.6,0.07)--(4.8,0.07);
\draw[warn,line width=2.4pt,opacity=.45] (3.4,-0.07)--(7.4,-0.07);
\node[ink] at (1.6,-0.38) {\small region $U$};\node[warn] at (6.4,-0.42) {\small region $V$};
\draw[ink,very thick,domain=0.6:4.8,samples=60] plot (\x,{1.5+0.5*sin(60*\x)});
\draw[warn,very thick,dashed,domain=3.4:7.4,samples=60] plot (\x,{1.5+0.5*sin(60*\x)});
\draw[gray,dotted] (3.4,0)--(3.4,2.3) (4.8,0)--(4.8,2.3);
\node at (4.1,2.5) {\small they agree here};
\node[ink] at (0.7,2.35) {\small data on $U$};\node[warn] at (7.3,2.35) {\small data on $V$};
\end{tikzpicture}
\end{center}

\subsection*{The spiral staircase}\addcontentsline{toc}{subsection}{The spiral staircase}

Gluing sounds harmless. Here is why it is interesting.

Walk around a circle and keep track of your angle. Near any place on the circle the angle is a perfectly good continuous function. But if you follow it all the way round, it has increased by $360$ degrees when you return. So there is no continuous angle function on the \emph{whole} circle. It exists near every place, but not all the way round.

A picture explains it. Above each point of the circle, stack all the possible values of its angle: $10^\circ$, $370^\circ$, $730^\circ$, and so on. Together they form an endless spiral staircase. Choosing an angle continuously over a region means choosing a piece of the staircase that lies above the region once. Over a short arc this is easy. Over the whole circle it is impossible: if you go round once, you are one floor up.

\begin{center}
\begin{tikzpicture}[scale=1.0]
\draw[ink,thick,domain=0:1080,samples=300,smooth] plot ({1.5*cos(\x)},{0.42*sin(\x)+\x/360*0.95+0.9});
\draw[thick] (0,0) ellipse (1.5 and 0.42);
\draw[warn,line width=2.2pt,domain=-60:20,samples=30] plot ({1.5*cos(\x)},{0.42*sin(\x)});
\draw[warn,line width=2.2pt,domain=300:380,samples=30] plot ({1.5*cos(\x)},{0.42*sin(\x)+\x/360*0.95+0.9});
\node[right] at (1.8,0) {\small the circle};\node[right,warn] at (1.9,1.9) {\small one choice of angle, over the marked arc};
\node[right,ink] at (1.9,3.1) {\small all possible angles};
\end{tikzpicture}
\end{center}

Two lessons will stay with us.
\begin{enumerate}
\item \emph{Every sheaf can be drawn like this}, as a space spread out in layers above the original space. Grothendieck uses the French word \emph{étale} for such a space, and moves back and forth between ``information that glues'' and ``layers above''.
\item \emph{The failure to go from local to global tells us about the shape.} The angle fails because the circle has a hole. On a disc, every sheaf of this kind has global choices. Measuring such failures systematically is called \emph{cohomology}.
\end{enumerate}

\subsection*{A world of varying sets}\addcontentsline{toc}{subsection}{A world of varying sets}

A sheaf assigns to each place a set of possible values, and these sets vary from place to place in a coherent way. So a sheaf is best thought of as a \emph{set that varies over the space}. If the space is a single point, there is no room to vary, and a sheaf is just a set.

Now take a fixed space $X$ and look at \emph{all} the varying sets over it at once, together with the maps between them. This is a whole mathematical world. Grothendieck's first main observation is that it behaves very much like the ordinary world of sets. You can form pairs, unions, quotients. You can speak of a varying group or a varying ring. Most arguments about sets go through word for word.

But not all of them, and the exceptions are instructive. In the ordinary world a statement is true or false. In the world over $X$, a statement can be \emph{true in some regions and not in others}. So the possible truth values are not two in number: there is one for each open region of $X$, namely the region where the statement holds.

Take for $X$ the real line, and the function $f(x)=x$. Consider the two statements ``$f$ is zero'' and ``$f$ is nonzero''. The second holds everywhere except at the origin. The first does not hold on any region at all, however small. So near the origin neither holds, and ``$f$ is zero or $f$ is nonzero'' is not true in this world. A rule of ordinary logic has failed, for a good reason. If you measure $f$ near the origin, with any margin of error, you can never settle the question.

\subsection*{Getting the space back}\addcontentsline{toc}{subsection}{Getting the space back}

We went from a space to a world of varying sets. Has something been lost? The second main observation is that almost nothing has.

How could one find the points of $X$, knowing only the world? Each point $x$ gives a way of looking at every varying set at once: take its value at $x$. So a point is a \emph{consistent way of turning varying sets into ordinary sets}. And one can prove that, for all reasonable spaces, every such consistent way comes from exactly one point. This is Theorem~\ref{thm:points}.

The regions can be recovered as well, since they are the truth values. So can the continuous maps from one space to another, the number of connected pieces, and the holes. For each notion of topology there is a translation into the language of the world above the space. Grothendieck insists that the translations are natural ones, and not just possible in principle \ts{18 May}{7:10}. A good part of April and May is spent on them.

\subsection*{The leap: a point with symmetry}\addcontentsline{toc}{subsection}{The leap: a point with symmetry}

Now comes the idea that gives the course its subject. There are worlds that behave like worlds of varying sets, and that do \emph{not} come from a space.

Here is the simplest. Consider sets equipped with a \emph{flip}: a rule that exchanges some of the elements in pairs, and leaves the others alone, so that flipping twice does nothing. A map between two such sets has to respect the flips. For instance, the set of complex solutions of a polynomial equation with real coefficients has a flip, namely complex conjugation.

\begin{center}
\begin{tikzpicture}[scale=1,>=stealth]
\foreach \x/\l in {0/a,1.6/b} {\fill (\x,0) circle (2.2pt);\node[below=3pt] at (\x,0) {\small $\l$};}
\draw[<->,ink,thick] (0.12,0.12) to[bend left=40] (1.48,0.12);
\fill (3.4,0) circle (2.2pt);\node[below=3pt] at (3.4,0) {\small $c$};
\draw[->,ink,thick] (3.32,0.12) .. controls (2.95,0.85) and (3.85,0.85) .. (3.48,0.12);
\node[right] at (4.4,0.2) {\small a set with a flip: $a$ and $b$ are exchanged, $c$ stays};
\end{tikzpicture}
\end{center}

This world shares all the good properties of a world of varying sets. So let us act as if it came from a space $B$, and ask what $B$ looks like, using the translations of the last section.

\begin{itemize}
\item \emph{How many points does it have?} One. Up to equivalence, the only consistent way of turning sets with a flip into ordinary sets is to forget the flip.
\item \emph{Is it just a point, then?} No. This one point has a symmetry: before forgetting, we could apply the flip everywhere, and nobody would notice.
\item \emph{Does it have holes?} Yes. Consider the set $\{a,b\}$ whose two elements are exchanged. It is not empty, but it has no element that one can single out in a way compatible with the flip. That is exactly the situation of the staircase: there are values locally, and no global choice.
\end{itemize}

So $B$ is a single point that knows about a symmetry, and it behaves as if it had a hole. No ordinary space with one point can do that.

A world that behaves like a world of varying sets is called a \emph{topos}, with plural \emph{topoi}. Grothendieck's proposal is to regard every topos as a space in a generalised sense. He says in his opening words that topoi are what topology is really about \ts{4 Apr}{0:11}. What ``behaves like'' should mean is made precise by a short list of axioms, found by Giraud. They are in Section~\ref{sec:def}, and they are the technical centre of the course.

\begin{remark*}
Be prepared for a double vision that also troubles the lecturer. The world of \emph{all} sets is immense. As a space it is a single point. The world is huge because there is so much that can vary, and the space is small because there is so little to vary over. He returns to this several times \ts{25 May}{9:12--9:16}.
\end{remark*}

\subsection*{Why anyone wanted this}\addcontentsline{toc}{subsection}{Why anyone wanted this}

The new spaces were not invented for their own sake. Three needs stood behind them.

\paragraph{Bad quotients.} Suppose that you want to regard two points of a shape as the same whenever a symmetry carries one to the other. Fold a square of paper along its diagonal and you get a triangle, which is a perfectly good space. But if a symmetry leaves a point fixed, the folded space forgets that this happened. And if the symmetries move each point all over the place, the folded space collapses into something useless. The topos of the situation has neither defect. It remembers everything (Example~\ref{ex:XG} and Section~\ref{sec:wild}).

\paragraph{Equations over finite fields.} Take a system of polynomial equations, and count its solutions in a finite number system such as the integers modulo $p$. In 1949 André Weil conjectured that these counts are governed by the holes of a shape. But in finite arithmetic there is no notion of nearness, so there is no shape in the usual sense. Grothendieck changed the meaning of ``local'': instead of looking at smaller and smaller \emph{regions}, one looks at \emph{coverings}, things that lie in layers above, like the staircase. This gives a topos, and the topos has holes that can be counted. The last of Weil's conjectures was proved in this way by Pierre Deligne while the course was going on, and the news arrives on the final day \ts{12 Jul}{5:28}.

\paragraph{Economy.} Topologists had their cohomology, and algebraists had a separate one for groups. Both are cohomology of a topos. One definition serves for both, and for many others.

The recipe behind the second item is general. Take some objects, and decide which families of them count as \emph{covering} another. This is called a \emph{site}. Every site gives a topos: its varying sets are the kinds of information that glue along the chosen coverings. Many different sites give the same topos, as a melody can be written down in several keys. Sites are the subject of early June, and of Section~\ref{sec:sites}.

\subsection*{Algebra turns into geometry}\addcontentsline{toc}{subsection}{Algebra turns into geometry}

In the second half of the course the direction changes. Until now we asked what varies over a space. Let us instead ask for a space \emph{over which a given kind of thing varies in the most general way}.

Start with the simplest question: yes or no? Take a space with two points, called ``yes'' and ``not yes'', and with just one non-trivial region, the one consisting of ``yes'' alone. A continuous map from $X$ to this little space sends some open region of $X$ to ``yes'', and the rest to ``not yes''. And any open region can be used. So
\[\text{maps from }X\text{ to the two-point space}\quad\longleftrightarrow\quad\text{open regions of }X.\]
The two-point space is \emph{the space of all answers to a yes-or-no question}. There is a single most general open region, and all others are obtained from it by means of maps.

\begin{center}
\begin{tikzpicture}[scale=1,>=stealth]
\draw[thick] (0,0) ellipse (1.9 and 0.95);\fill[ink!25] (-0.4,0.05) ellipse (0.95 and 0.5);\draw[ink,thick,dashed] (-0.4,0.05) ellipse (0.95 and 0.5);
\node[ink] at (-0.4,0.05) {\small $U$};\node at (1.55,-1.0) {\small $X$};
\fill[ink] (5.2,0.45) circle (2.4pt);\node[right=4pt,ink] at (5.2,0.45) {\small yes};\fill (5.2,-0.45) circle (2.4pt);\node[right=4pt] at (5.2,-0.45) {\small not yes};
\draw[->,ink,thick] (0.6,0.2) to[bend left=12] (5.0,0.47);\draw[->,thick] (1.2,-0.35) to[bend right=10] (5.0,-0.47);
\end{tikzpicture}
\end{center}

Can one do the same with ``group'' in place of ``yes or no''? Is there a space of all groups, such that a map from $X$ to it is the same thing as a group varying over $X$? Among ordinary spaces there is not. Two groups can be the same in several different ways, so the points of such a space would have to carry symmetries. But points of a \emph{topos} are allowed to do that. And in the world of topoi the answer is yes. There is a topos whose points are the groups. There is another whose points are the rings, and another whose points are simply the sets. Such a topos is called the \emph{classifying topos} of the structure in question.

What is more, all of this can be reversed. On the last day Grothendieck proves, after some struggle, that \emph{every} topos is the classifying topos of some kind of algebraic structure. So the following two notions are the same:
\begin{center}
a kind of algebraic structure \qquad and\qquad a generalised space.
\end{center}
To impose an additional law on a structure is to pass to a smaller space inside the larger one. To compare two kinds of structure is to draw a map between two spaces. This is the destination of the course, and it is the content of Section~\ref{sec:classifying}.

And what about the one-point space $B$ with a flip? A map from $X$ to it turns out to be a two-layered staircase over $X$, in which the flip exchanges the two layers. Over the circle there are two of these. One consists of two separate circles, and the other is a single loop that closes up after going round twice. So even this strange little space answers a very concrete question.

\subsection*{What to expect from the recordings}\addcontentsline{toc}{subsection}{What to expect from the recordings}

The sessions up to 6~June are lectures. He speaks slowly and explains why each thing is done. He prefers to state facts and give the reason in a sentence, and often leaves the checking to ``your desk''. From 20~June the tone changes, and the recordings become a record of someone doing research in public. He gets stuck. He withdraws what he said the week before. People in the room correct him. Few mathematicians of his standing have left such a document, and many listeners will find it the best reason for going through the difficult parts.

Here are the main words once more, with their plain meaning. If you keep these in mind you can follow the thread even where the details are out of reach.

\begin{center}\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.66\textwidth}@{}}
\toprule
\textbf{Word}&\textbf{Plain meaning}\\\midrule
sheaf&information that can be restricted and glued; a set that varies over a space\\
stalk at a point&the value of a varying set at that point\\
section&a choice of one value at each place, made continuously\\
category&a world of objects together with the maps between them\\
functor&a consistent way of translating one world into another\\
topos&a world that behaves like the varying sets over some space; the generalised space behind it\\
point of a topos&a consistent way of turning varying sets into ordinary sets\\
site, topology&a choice of what counts as a covering; a recipe for a topos\\
torsor&like the staircase: layers permuted by a symmetry, with no preferred layer\\
cohomology&a measure of the failure to pass from local to global\\
classifying topos&the space of all structures of a given kind\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{How to go on.} Section~\ref{sec:start} sets up the language of categories. If it feels dry, read only the lemma of Yoneda and come back when you need the rest. Section~\ref{sec:sheaves} repeats the first half of this introduction with proofs. In Section~\ref{sec:topoi}, the directed graphs of Section~\ref{sec:graphs} make a good companion: they are a topos that you can draw.
\newpage

\section{Before you start}\label{sec:start}

\subsection{What these lectures are}

In the spring and summer of 1973 Grothendieck gave three courses at Buffalo: on algebraic geometry, on algebraic groups, and on topoi. This is a commentary on the third. It was the least formal of the three. He announced four sessions and gave thirteen. He opened by saying that he regarded the subject as ``essentially on general topology'' \ts{4 Apr}{0:11}, and that remark is the best guide to everything that follows.

The course falls into two halves with different characters.

\begin{itemize}
\item \textbf{April to 6 June: the lectures proper.} Sheaves on a space, the passage from a space to its category of sheaves, the definition of a topos, many examples, and a first account of sites. The material is standard now, and was already in SGA~4. What the lectures add is the order in which he takes things, and his running explanation of why.
\item \textbf{20 June to 12 July: a working seminar.} He says at the start that he has prepared nothing \ts{20 Jun}{5:12:09}. He then tries, aloud, to build a general theory of algebraic structure in which each kind of structure is represented by a category. Much of it is provisional. He states things, finds they are wrong, and repairs them the following week. On the last day the two halves join: the algebraic theories that make sense in topoi turn out to be the topoi themselves.
\end{itemize}

You need some topology (open sets, continuous maps, covering spaces), basic algebra (groups, rings, modules), and the word ``functor''. You do not need sheaves or schemes. Examples from algebraic geometry are marked as such and can be skipped.

\subsection{The idea in one page}

A topological space $X$ has a category of sheaves $\Sh(X)$. Grothendieck writes $\Top(X)$ for it. Think of a sheaf on $X$ as a set that varies continuously over $X$. If $X$ is a point, a sheaf is just a set. So $\Sh(X)$ is a kind of universe of sets, spread out over $X$.

Three observations drive the course.

\begin{enumerate}
\item \textbf{The category $\Sh(X)$ behaves very much like $\Set$.} Almost any statement about sets that can be phrased with finite limits and arbitrary colimits remains true for sheaves.
\item \textbf{The category $\Sh(X)$ remembers $X$.} For reasonable spaces, points, open sets, continuous maps, connectedness, cohomology and the fundamental group can all be read off from it.
\item \textbf{There are other categories with the properties in (1)} which do not come from any space. For example, the category of sets with an action of a fixed group $G$.
\end{enumerate}

So one declares the categories in (3) to be spaces of a more general kind, and calls them \emph{topoi}. Observation (2) says that this enlarges the world of spaces without losing it. The category $G$-$\Set$ becomes a ``space'' with one point, whose cohomology is the cohomology of the group $G$ and whose fundamental group is $G$.

\begin{center}
\begin{tikzcd}[column sep=huge]
\text{space } X \arrow[r,"\text{sheaves}"] & \Sh(X) \arrow[r,hook,"\text{axiomatise}"] & \text{topos } \cE \arrow[l,bend left=30,dashed,"\text{points}"]
\end{tikzcd}
\end{center}

There is a parallel with rings. A compact Hausdorff space is determined by its ring of continuous functions, and a commutative ring that is not a function ring can still be treated geometrically, by pretending that it is one. A topos plays the part of the ring here, with $\Set$-valued functions in place of numerical ones.

\begin{remark}[Two pictures at once]\label{rem:two}
One topos is described by a very large category and thought of as a possibly tiny space. The one-point space corresponds to the category of \emph{all} sets. The empty space corresponds to the category with one object and one arrow. Grothendieck returns to this difficulty repeatedly \ts{25 May}{9:12--9:16}, and wishes for a notation that would separate the two \ts{30 May}{0:02:50}. In this commentary $\cE$ denotes the category. When we say ``the space $\cE$'' we mean the geometric object of which $\cE$ is the category of sheaves. Constructions often reverse direction between the two pictures: the disjoint \emph{sum} of the spaces is the \emph{product} of the categories.
\end{remark}

\subsection{How to use this commentary}

Sections \ref{sec:sheaves} to \ref{sec:classifying} follow the lectures roughly in order. Each opens with a box saying which sessions it covers.

\textbf{Timestamps.} A reference such as \ts{18 May}{7:41} points to the timestamp printed in the margin of the transcription, in hours and minutes. The transcription's clock restarts at the sessions of 4~April, 30~May, 2~July and 12~July. That fits the division of the YouTube upload of the topos lectures into four videos, so the timestamps should be positions within those videos. I inferred this from the numbering and have not checked it against playback.

\textbf{Who says what.} A statement with a timestamp is his, in my paraphrase. Proofs are mine unless I say otherwise: he usually sketches or omits them. Boxes headed \emph{Correction} mark places where what he says is mistaken, or was later settled differently.

\subsection{Categories: what you will need}

He assumes ``the language of categories'' and then explains a good deal of it on 4~April. Here is the part that is used all the time.

\paragraph{Yoneda.} For an object $X$ of $\cC$ write $h_X=\Hom(-,X)\colon\cC\op\to\Set$. The category of all functors $\cC\op\to\Set$ is written $\hC$, and its objects are called \emph{presheaves} on $\cC$.

\begin{lemma}[Yoneda]\label{lem:yoneda}
For every presheaf $F$ there is a natural bijection $\Hom(h_X,F)\cong F(X)$, sending $\alpha$ to $\alpha_X(\id_X)$. In particular $X\mapsto h_X$ is a fully faithful functor $\cC\to\hC$.
\end{lemma}
\begin{proof}
Given $s\in F(X)$ define $\alpha_Y(u)=F(u)(s)$ for $u\colon Y\to X$. Naturality of any $\alpha$ forces $\alpha_Y(u)=\alpha_Y(h_X(u)(\id_X))=F(u)(\alpha_X(\id_X))$, so $\alpha$ is determined by $\alpha_X(\id_X)$, and the two assignments are inverse.
\end{proof}

This is the source of a habit you will see throughout. To say something about an object $X$, describe the sets $X(Z)=\Hom(Z,X)$ for variable $Z$. To construct an object, describe the functor it should represent, then show that the functor is representable. A group object, for instance, is an object $G$ together with a group structure on each $G(Z)$, natural in $Z$ \ts{11 May}{5:06}.

\paragraph{Limits.} He uses the older names. \emph{Inverse limits} are limits: products, fibre products, kernels of double arrows (equalisers), the final object. \emph{Direct limits} are colimits: sums, cokernels of double arrows (coequalisers), amalgamated sums (pushouts), the initial object. A category with products and equalisers has all limits.

A category $I$ is \emph{filtering} if every finite diagram in $I$ has a cocone. In $\Set$, filtering colimits commute with finite limits. This innocuous-looking fact is responsible for the good behaviour of stalks, for the construction of the associated sheaf, and in the end for the definition of a topos.

\begin{example}\label{ex:filt}
Why finite? Take the sequence $\Z\to\Z\to\cdots$ of maps $n\mapsto 2n$, with colimit $\Z[\tfrac12]$. The product of infinitely many copies of the colimit contains $(1,\tfrac12,\tfrac14,\dots)$, which has unbounded denominators, so it does not come from any single stage. The map from the colimit of the products to the product of the colimits is not surjective. Infinite products and filtering colimits do not commute.
\end{example}

\paragraph{Adjoints.} Functors $L\colon\cC\to\mathcal D$ and $R\colon\mathcal D\to\cC$ are adjoint, with $L$ on the left, if $\Hom(LX,Y)\cong\Hom(X,RY)$ naturally in both variables.

\begin{lemma}\label{lem:adj}
A left adjoint commutes with all colimits, and a right adjoint with all limits.
\end{lemma}
\begin{proof}
$\Hom(L\colim X_i,Y)\cong\Hom(\colim X_i,RY)\cong\lim\Hom(X_i,RY)\cong\lim\Hom(LX_i,Y)\cong\Hom(\colim LX_i,Y)$. Apply Yoneda. The other case is dual.
\end{proof}

Grothendieck will often argue in the converse direction: a functor that commutes with colimits \emph{has} a right adjoint. That needs a hypothesis on size, which is one of the reasons generators appear in the definition of a topos. The statement he relies on \ts{25 May}{9:58} is the following.

\begin{lemma}\label{lem:rep}
Let $\cE$ be a category with all small colimits and a small set of generators, and suppose that epimorphic families in $\cE$ are well behaved, as they are in a topos. Then a functor $P\colon\cE\op\to\Set$ is representable if and only if it turns colimits in $\cE$ into limits of sets.
\end{lemma}

The idea is this. Consider the category of pairs $(X,s)$ with $s\in P(X)$. Since $P$ turns colimits into limits, this category has colimits. A representing object for $P$ is precisely a final object of it. One builds that by gluing together the pairs $(X,s)$ with $X$ a generator, of which there is only a set.

\paragraph{Exact functors.} A functor is \emph{left exact} if it commutes with finite limits. It is \emph{conservative} if it detects isomorphisms: $F(u)$ invertible implies $u$ invertible. Here is a small lemma that he uses without comment and that repays a moment's thought.

\begin{lemma}\label{lem:mono}
Let $F$ be left exact and conservative. Then $u$ is a monomorphism if and only if $F(u)$ is. If $F$ also commutes with pushouts, the same holds for epimorphisms.
\end{lemma}
\begin{proof}
A map $u\colon X\to Y$ is a monomorphism exactly when the diagonal $X\to X\times_YX$ is an isomorphism, and $F$ carries the diagonal of $u$ to the diagonal of $F(u)$. Dually, $u$ is an epimorphism exactly when the fold map $Y\sqcup_XY\to Y$ is an isomorphism.
\end{proof}

\paragraph{Equivalence, not isomorphism.} Two categories are equivalent if there are functors both ways whose composites are isomorphic to the identities. Throughout, ``the same topos'' means an equivalent category \ts{25 May}{9:00}. In the seminar half he is more insistent: universal problems whose solutions are categories have solutions unique only up to equivalence, and the equivalence is itself unique only up to a unique isomorphism \ts{20 Jun}{5:44}.

\paragraph{Size.} There are too many sets for ``the category of all functors from $\Set$ to $\Set$'' to be harmless. He handles this with \emph{universes}: a universe is a set of sets closed under all the usual operations, and one works with sets inside a fixed one, calling them \emph{small} \ts{11 May}{2:57--2:59}. You can read ``small'' as ``an honest set'' and ignore the matter until Section~\ref{sec:algebra}, where it causes real trouble.

\subsection{A dictionary of terms}

\begin{center}\small
\begin{tabular}{@{}p{0.36\textwidth}p{0.56\textwidth}@{}}
\toprule
\textbf{In the lectures} & \textbf{Common usage today}\\\midrule
inverse limit, direct limit & limit, colimit\\
topos & Grothendieck topos\\
morphism of topoi & geometric morphism\\
fibre functor & point of the topos (via $p^*$); stalk functor\\
essential point & point $p$ for which $p^*$ has a left adjoint\\
subtopos & subtopos; quotient theory in the logical reading\\
generating / strictly generating family & separating family / dense subcategory (roughly; see Section~\ref{sec:errors})\\
base change & pullback\\
amalgamated sum & pushout\\
torsor, principal homogeneous space & torsor, principal bundle\\
2-direct limit, 2-inverse limit & bicolimit or pseudo-colimit, pseudo-limit\\
analyseur (Lazard) & roughly, a clone or one-sorted Lawvere theory\\
constructions on a theory & objects of its syntactic or classifying category\\
\bottomrule
\end{tabular}
\end{center}
\newpage
\section{Sheaves}\label{sec:sheaves}
\begin{guide}
\textbf{4 April} and \textbf{11 May}, with the first twenty minutes and the middle of \textbf{18 May}. He takes sheaves from scratch and promises no prerequisites. There is a gap in the recording of 4~April between about 1:05 and 1:12. If you already know sheaves, go straight to the discussion of epimorphisms \ts{11 May}{4:53--4:57} and of torsors \ts{11 May}{2:33--2:41}, which carry most of what is needed later.
\end{guide}

\subsection{Presheaves and the sheaf condition}

Let $X$ be a topological space and $\cO(X)$ its set of open subsets, ordered by inclusion and regarded as a category with one arrow $U\to V$ when $U\subseteq V$. A \emph{presheaf} on $X$ is a functor $F\colon\cO(X)\op\to\Set$: a set $F(U)$ for each open $U$, and a restriction map $F(V)\to F(U)$, written $s\mapsto s|_U$, for $U\subseteq V$. Elements of $F(U)$ are called sections of $F$ over $U$.

\begin{definition}
A presheaf $F$ is a \emph{sheaf} if for every open cover $U=\bigcup U_i$ the diagram
\[\begin{tikzcd} F(U)\arrow[r] & \prod_i F(U_i)\arrow[r,shift left]\arrow[r,shift right] & \prod_{i,j}F(U_i\cap U_j)\end{tikzcd}\]
is exact, meaning that the first map identifies $F(U)$ with the families $(s_i)$ such that $s_i=s_j$ on $U_i\cap U_j$. If the first map is only injective, $F$ is called \emph{separated}.
\end{definition}

In words: sections that agree on overlaps glue, uniquely. He is careful to split the condition into two halves \ts{4 Apr}{0:09--0:16}, because the construction of the associated sheaf on 6~June will gain one half at a time.

\begin{example}[The empty set]\label{ex:empty}
The empty set is covered by the empty family. The empty product is a one-point set, so $F(\emptyset)$ is a one-point set for every sheaf $F$. It follows that the constant presheaf $U\mapsto\{0,1\}$ is never a sheaf, even on the empty space \ts{4 Apr}{1:52}.
\end{example}

\begin{example}
Continuous maps from open subsets of $X$ to a fixed space $E$ form a sheaf, since continuity is a local condition. So do differentiable functions on a manifold, holomorphic functions on a complex manifold, distributions, and the closed subsets of variable opens $U$. Bounded functions do not form a sheaf: boundedness on each piece does not give boundedness on the union. The test is always whether the condition is \emph{local}.
\end{example}

\begin{example}[Sections of a map]
Let $\pi\colon E\to X$ be continuous. For $U$ open in $X$, let $\Gamma_E(U)$ be the set of continuous $s\colon U\to E$ with $\pi s=\id_U$. This is a sheaf, and it is the reason elements of $F(U)$ are called sections \ts{4 Apr}{0:30--0:32}.
\end{example}

\subsection{Sheaves as spaces}

The last example is universal. Every sheaf arises in this way from a map of a special kind.

\begin{definition}
A map $\pi\colon E\to X$ is \emph{étale}, and $E$ is an \emph{étale space} over $X$, if every $e\in E$ has an open neighbourhood $V$ such that $\pi(V)$ is open and $\pi\colon V\to\pi(V)$ is a homeomorphism.
\end{definition}

A listener proposed ``local homeomorphism''. Grothendieck preferred to import the French word, because he wanted one adjective that would serve equally for differentiable maps, analytic maps and algebraic varieties \ts{4 Apr}{0:52--0:54}.

\begin{example}\label{ex:zn}
The map $\C\to\C$, $z\mapsto z^n$ with $n\ge2$, is étale away from the origin. It is not étale at $0$: every neighbourhood of $0$ in the source contains $n$ points over each small nonzero value. Removing the origin gives the $n$-sheeted covering $\C^*\to\C^*$ \ts{4 Apr}{1:02--1:05}.
\end{example}

Étale is weaker than ``covering''. An open inclusion is étale. So is the line with two origins over the line. Étale spaces need not be Hausdorff even when $X$ is.

\begin{definition}
The \emph{stalk} of a presheaf $P$ at $x\in X$ is $P_x=\colim_{U\ni x}P(U)$, a filtering colimit. The image in $P_x$ of $s\in P(U)$ is the \emph{germ} $s_x$.
\end{definition}

\begin{theorem}\label{thm:etale}
Taking sections gives an equivalence between the category of étale spaces over $X$ and the category $\Sh(X)$. The inverse sends $F$ to $E_F=\coprod_{x\in X}F_x$, topologised by declaring $\{s_x:x\in U\}$ open for each $U$ and each $s\in F(U)$.
\end{theorem}
\begin{proof}
The sets $D(s)=\{s_x:x\in U\}$ form a basis of a topology: if $s_x=t_x$ then $s$ and $t$ agree on some neighbourhood $W$ of $x$, so $D(s|_W)\subseteq D(s)\cap D(t)$. The projection $D(s)\to U$ is a homeomorphism, so $E_F\to X$ is étale.

There is a natural map $F(U)\to\Gamma_{E_F}(U)$, $s\mapsto(x\mapsto s_x)$. Suppose $F$ is a sheaf. The map is injective, since $s_x=t_x$ for all $x\in U$ gives a cover of $U$ on whose members $s=t$. It is surjective: a continuous section $\sigma$ satisfies $\sigma(x)=(s^{(x)})_x$ for some $s^{(x)}\in F(U_x)$, and by continuity $\sigma=s^{(x)}$ near $x$. After shrinking, the local sections $s^{(x)}$ have the same germs on overlaps, hence agree there, and glue.

In the other direction, let $E\to X$ be étale. The map $E_{\Gamma_E}\to E$, $s_x\mapsto s(x)$, is bijective on fibres. Through each $e$ there passes a local section by the definition of étale, and two sections through $e$ both invert the same local homeomorphism near $e$, so they agree near $\pi(e)$. It is a bijection between étale spaces over $X$ compatible with projections, so it is a homeomorphism.
\end{proof}

If $P$ is only a presheaf, $\Gamma_{E_P}$ is still a sheaf, and the map $P\to\Gamma_{E_P}$ is universal among maps from $P$ to sheaves. This gives the \emph{associated sheaf} $aP$. Two properties of it matter:
\[\Hom_{\Sh}(aP,F)\cong\Hom(P,F)\ \text{ for } F \text{ a sheaf},\qquad\text{and}\qquad a\text{ is left exact.}\]
The first says that $a$ is left adjoint to the inclusion $\Sh(X)\subset\widehat{\cO(X)}$. The second holds because $P$ and $aP$ have the same stalks, and stalks are filtering colimits. On 11~May he proves the equivalence and these two properties in one stroke \ts{11 May}{4:18--4:41}. This argument uses the points of $X$. On 6~June he gives a second construction that does not, and which works in every site.

\begin{remark}[Two languages]
He stresses the need to pass freely between the two descriptions \ts{4 Apr}{1:00}. Sections are best for limits and direct images. Étale spaces are best for colimits and inverse images: the sum of a family of étale spaces is just their disjoint union, whereas in terms of sections one must sheafify.
\end{remark}

\subsection{Working at stalks}\label{sec:stalks}

\begin{proposition}\label{prop:stalks}
Each stalk functor $\Sh(X)\to\Set$, $F\mapsto F_x$, commutes with finite limits and with arbitrary colimits. The stalk functors are jointly conservative: a map $u$ of sheaves is an isomorphism if and only if every $u_x$ is a bijection.
\end{proposition}
\begin{proof}
Finite limits of sheaves are computed on sections, and filtering colimits commute with them. Colimits of sheaves are obtained by applying $a$ to colimits of presheaves. $P$ and $aP$ have the same stalks, and colimits commute with colimits. If every $u_x$ is bijective, then the induced map of étale spaces is a bijection which is a local homeomorphism, so it is a homeomorphism.
\end{proof}

With Lemma~\ref{lem:mono}, $u$ is a monomorphism (epimorphism) if and only if all $u_x$ are injective (surjective). For monomorphisms this is the same as injectivity on sections. For epimorphisms it is not, and the difference is the whole point of the subject.

\begin{example}[Epimorphisms are not surjective on sections]\label{ex:exp}
On $X=\C^*$ let $\cO$ be the sheaf of holomorphic functions and $\cO^*$ the sheaf of nowhere vanishing ones. The map $\exp\colon\cO\to\cO^*$ is an epimorphism, because every nonvanishing function has a logarithm locally. But the function $z\in\cO^*(\C^*)$ has no global logarithm. So $\cO(X)\to\cO^*(X)$ is not surjective.
\end{example}

He draws the moral at once. An epimorphism lets you lift a section near each point, on a neighbourhood that depends on the section. Cohomology measures the obstruction to doing globally what one can do locally \ts{11 May}{4:53--4:57}.

\subsection{As good as sets, with a grain of salt}\label{sec:yoga}

Now comes the principle that the definition of a topos will turn into an axiom. He calls it a \emph{yoga}. Take any statement about sets that says: whenever some diagrams are limits or colimits, some other diagram is one too, where only \emph{finite} limits and \emph{arbitrary} colimits occur. Such a statement holds in $\Sh(X)$. The proof is always the same. Apply the stalk functors, which preserve everything mentioned, use the statement in $\Set$, and conclude because stalks are jointly conservative.

\begin{example}
In $\Set$, colimits commute with base change: if $K$ is the coequaliser of $F\rightrightarrows G$ over $H$ and $H'\to H$ is any map, then $K\times_HH'$ is the coequaliser of the pulled back diagram. In $\Set$ this is clear, by looking at one fibre of $K\to H$ at a time. So it holds for sheaves. He works through a version of this argument on the first day, using the associated sheaf functor in place of stalks \ts{4 Apr}{2:18--2:24}. The same reasoning shows that sums are disjoint, and that every equivalence relation is the kernel pair of its quotient.
\end{example}

\begin{example}[The grain of salt]\label{ex:salt}
In $\Set$ a product of surjections is surjective. For sheaves this fails for infinite products. Let $X=\R$ and $U_i=(-\frac1i,\frac1i)$, and put
\[F_i=U_i\sqcup(\R\setminus\{0\}),\]
an étale space over $\R$. Each $F_i\to\R$ is surjective, so it is an epimorphism onto the final sheaf. A section of $\prod F_i$ near $0$ is a family of sections $s_i$ of $F_i$ on one common neighbourhood $V$ of $0$, which we may take connected. Since $s_i(0)$ must lie in the piece $U_i$ and $V$ is connected, $s_i(V)\subseteq U_i$, so $V\subseteq U_i$ for every $i$. That is impossible. So $\prod F_i\to\R$ has empty stalk at $0$ and is not an epimorphism.
\end{example}

He finds this example at the board after one false start, with help from the room \ts{18 May}{7:00--7:05}. It is worth hearing. He then observes that the property ``products of epimorphisms are epimorphisms'' holds when $X$ is compact and totally disconnected, and that it is roughly a strong form of total disconnectedness \ts{18 May}{7:05--7:08}. The remark comes back in Section~\ref{sec:presheaftopoi}.

\subsection{Varying the space}\label{sec:varying}

Let $f\colon X\to Y$ be continuous. There are two functors.
\begin{itemize}
\item \textbf{Direct image} $f_*\colon\Sh(X)\to\Sh(Y)$, given by $(f_*F)(V)=F(f^{-1}V)$.
\item \textbf{Inverse image} $f^*\colon\Sh(Y)\to\Sh(X)$. In terms of étale spaces, $f^*G=G\times_YX$.
\end{itemize}

\begin{proposition}\label{prop:fstar}
$f^*$ is left adjoint to $f_*$, so $\Hom(f^*G,F)\cong\Hom(G,f_*F)$. The functor $f^*$ commutes with arbitrary colimits and with finite limits. On stalks, $(f^*G)_x=G_{f(x)}$.
\end{proposition}
\begin{proof}
A map of étale spaces $G\times_YX\to F$ over $X$ amounts, for each section of $G$ over $V$, to a section of $F$ over $f^{-1}V$, compatibly with restriction. That is a map $G\to f_*F$. The formula for stalks is clear from the fibre product. Since stalks at points of $X$ are jointly conservative and $G\mapsto G_{f(x)}$ preserves finite limits, so does $f^*$. Colimits are preserved because $f^*$ is a left adjoint.
\end{proof}

If $Y$ is a point, $f_*F=F(X)$ is the set of global sections, and $f^*I=I_X$ is the constant sheaf, with étale space $X\times I$. If $X$ is a point $y$ of $Y$, then $f^*$ is the stalk functor at $y$. Notice that inverse image is a generalised stalk, and direct image a generalised global section functor. The pair $(f^*,f_*)$, with $f^*$ left exact, will become the \emph{definition} of a map between topoi.

\subsection{Algebra inside a category of sheaves}\label{sec:alginside}

What is a sheaf of groups? A group object in $\Sh(X)$: a sheaf $G$ with maps $G\times G\to G$, $e\to G$, $G\to G$ satisfying the usual identities. Equivalently, every $G(U)$ is a group and restrictions are homomorphisms. The same goes for rings, modules, Lie algebras, and any structure described by operations and identities. The definition uses finite products only.

He divides algebraic structures into two kinds, and the division governs the rest of the course \ts{11 May}{4:58--4:59}.

\paragraph{First kind: structures defined with finite limits alone.} Groups, rings, modules, and also categories, since composition is defined on a fibre product. Any left exact functor preserves them. So both $f^*$ and $f_*$ do. For these, the structure on a sheaf can be checked and described on each $F(U)$.

\paragraph{Second kind: structures whose definition also needs colimits.} He gives comodules (because tensor products are colimits), torsors, fields and integral domains. Functors like $f^*$ preserve them, because they preserve finite limits and all colimits. But $f_*$ need not, and it is wrong to test them on sections.

\begin{example}[Torsors]\label{ex:torsor}
A torsor under a group $G$ is a set $P$ on which $G$ acts simply transitively and which is \emph{not empty}. Simple transitivity says that $G\times P\to P\times P$, $(g,p)\mapsto(gp,p)$, is bijective, which only mentions products. Non-emptiness says that $P\to e$ is an epimorphism onto the final object, and that is a condition on a colimit. So for a sheaf of groups $G$ on $X$, a $G$-torsor is a sheaf $P$ with an action such that
\[G\times P\xrightarrow{\ \sim\ }P\times P\quad\text{and}\quad P\to e\text{ is an epimorphism.}\]
Every stalk $P_x$ is then non-empty, but $P(X)$ may be empty. In fact $P(X)\neq\emptyset$ if and only if $P\cong G$: a section $p$ gives the isomorphism $g\mapsto gp$. He calls the torsors with no section ``really interesting things'' \ts{11 May}{2:38}.
\end{example}

\begin{example}
Let $X$ be the circle, and let $G$ be the constant group $\{\pm1\}$. The connected double cover of the circle is a $G$-torsor with no global section, so it is not trivial. Similarly the logarithms of the function $z$ on $\C^*$ form a torsor under the constant sheaf $2\pi i\Z$. It has no section, by Example~\ref{ex:exp}.
\end{example}

\begin{example}[Fields and domains]\label{ex:field}
At the end of 11~May someone asked how to say ``integral domain'' without elements, and he got stuck. A week later he returned with the answer \ts{18 May}{5:54--6:11}. Let $A$ be a ring object. Its units form a subobject $A^*\subseteq A$, constructed as a fibre product: the pairs $(x,y)$ with $xy=1$, projected to $x$.
\begin{itemize}
\item $A$ is a \textbf{field} if $A^*\sqcup e\to A$, the inclusion on $A^*$ and zero on $e$, is an isomorphism.
\item $A$ is an \textbf{integral domain} if $A\sqcup A\to\{(x,y):xy=0\}$, given by $x\mapsto(x,0)$ and $y\mapsto(0,y)$, is an epimorphism, and the subobject of $e$ where $0=1$ is the initial object.
\end{itemize}
For a sheaf of rings these conditions can be tested on stalks. So the sheaf of meromorphic functions on a connected Riemann surface is a field object. But its ring of sections over a disconnected open set is a product of fields, which is not a field. Indeed no sheaf of rings can have a field of sections over \emph{every} open set, because $F(\emptyset)$ is a point and there $0=1$ \ts{18 May}{6:14}.

The definition says: locally, every element is zero or invertible. For the ring of continuous real functions on $\R$, neither alternative holds near the origin for the function $x$. So the sheaf of continuous functions is not a field in this sense, although its stalks are local rings.
\end{example}

\begin{exercise}
Show that the sheaf of holomorphic functions on a connected Riemann surface is an integral domain in the sense above but not a field.
\end{exercise}

The device in this example is general. An axiom is always put in the form \emph{a certain arrow, built from the structure by finite limits and colimits, is an isomorphism}. For example, ``$u\colon X\to Y$ is an epimorphism'' becomes ``$Y\sqcup_XY\to Y$ is an isomorphism''. Remember this. It is how he will define an axiom in Section~\ref{sec:algebra}.
\newpage
\section{From spaces to topoi}\label{sec:topoi}
\begin{guide}
\textbf{18 May} (from 6:23), \textbf{25 May}, \textbf{30 May} and the first hour of \textbf{4 June}. This is the heart of the course. If you listen to only one session, make it 25~May: Giraud's axioms \ts{25 May}{8:36--8:55}, the examples \ts{25 May}{9:08--9:42}, and morphisms \ts{25 May}{10:28--10:58}. The last twenty minutes of 18~May, on sober spaces, prepare for it.
\end{guide}

\subsection{What else a category of sheaves contains}

\paragraph{Localisation.} Let $U$ be a sheaf on $X$, regarded as an étale space over $X$. A space étale over $U$ is the same as a space étale over $X$ with a map to $U$. So
\begin{equation}\label{eq:slice}\Sh(U)\simeq\Sh(X)/U,\end{equation}
where $\cE/U$ denotes the category of objects of $\cE$ with a map to $U$ \ts{18 May}{5:42--5:45}. The restriction functor $\Sh(X)\to\Sh(U)$ becomes $F\mapsto F\times U$. When $U$ is an open subset of $X$ this is ordinary restriction. The formula defines a notion of restriction to \emph{any} object of \emph{any} topos.

\paragraph{Internal Hom.} For sheaves $F$ and $G$, the rule $U\mapsto\Hom(F|_U,G|_U)$ is a sheaf, written $\sHom(F,G)$. It is characterised by
\[\Hom(Z,\sHom(F,G))\cong\Hom(Z\times F,G).\]

\paragraph{Power objects.} The rule $U\mapsto\{\text{subsheaves of }F|_U\}$ is a sheaf $P(F)$, characterised by $\Hom(Z,P(F))\cong\{\text{subobjects of }Z\times F\}$. In particular $P(e)$ is the sheaf $U\mapsto\cO(U)$ of open subsets, and $P(F)\cong\sHom(F,P(e))$ \ts{18 May}{6:41--6:44}. In $\Set$, $P(e)$ is a two-element set and we recover the description of subsets by characteristic functions. Today $P(e)$ is written $\Omega$ and called the \emph{subobject classifier}.

He points out that one can now do mathematics \emph{inside} $\Sh(X)$, for instance define a topology on a sheaf by means of a subsheaf of $P(F)$ \ts{18 May}{6:44--6:47}. And then he issues a warning. These operations are not compatible with inverse images.

\begin{example}\label{ex:omega}
On $X=\R$, the stalk of $P(e)$ at $0$ is the set of germs of open sets at $0$. It is infinite: it contains the germs of $\emptyset$, $\R$, $(0,\infty)$, $(-\infty,0)$, $\R\setminus\{0\}$, and so on. But $P(e_0)=P(\text{point})$ has two elements. So $(P(e))_0\neq P(e_0)$.
\end{example}

There is always a comparison map $f^*\sHom(F,G)\to\sHom(f^*F,f^*G)$. It is an isomorphism when $f$ is étale, and rarely otherwise \ts{18 May}{6:48--6:52}. The distinction becomes decisive in July. Structures built with finite limits and colimits travel along morphisms of topoi, and structures built with $\sHom$ and $P$ do not.

\subsection{Topology, read from the category}\label{sec:readoff}

How much topology is visible in $\Sh(X)$? He wants the translation to be natural as well as possible \ts{18 May}{7:10}. Write $\cE=\Sh(X)$ and let $e$ be its final object. As an étale space $e$ is $X$ itself, and its subobjects are the open subsets of $X$.

\begin{center}\small
\begin{tabular}{@{}p{0.33\textwidth}p{0.6\textwidth}@{}}
\toprule
\textbf{Topology of $X$}&\textbf{In terms of $\cE$}\\\midrule
$X$ is empty & $\emptyset\to e$ is an isomorphism; $\cE$ is equivalent to the one-arrow category\\
$X$ is connected & $e$ is not a sum of two non-initial objects\\
cohomology $H^i(X,A)$ & right derived functors of $\Gamma(F)=\Hom(e,F)$ on abelian group objects\\
covering spaces of $X$ & locally constant objects of $\cE$\\
$H^1(X,G)$, $G$ non-abelian & isomorphism classes of $G$-torsors in $\cE$\\
$\pi_1(X)$ & determined by $G\mapsto H^1(X,G)$ for discrete $G$\\
homotopy type & Artin--Mazur construction, from coverings and their nerves\\
$f\colon X\to Y$ has dense image & $f_*(\emptyset)=\emptyset$\\
\bottomrule
\end{tabular}
\end{center}

\begin{caution}[Correction: dense image]
On 18~May he says that $f(X)$ is dense in $Y$ exactly when $f^*$ is faithful \ts{18 May}{7:47}. The right criterion is the one in the table, which he gives himself on 4~June \ts{4 Jun}{4:03--4:05}. Faithfulness is stronger. Take $f$ to be the inclusion of $U=\R\setminus\{0\}$ in $\R$, which has dense image, and let $G$ be the sheaf with stalk $\{0,1\}$ at the origin and a point elsewhere. The two sections of $G$ over $\R$ become equal on $U$, so $f^*$ is not faithful. For sober spaces $f^*$ is faithful when $f$ is surjective.
\end{caution}

Three of these deserve comment.

\emph{Cohomology.} Abelian group objects of $\cE$ form an abelian category in which filtering colimits are exact and there is a generator. By the theorem of Grothendieck's Tôhoku paper it has enough injectives, so derived functors exist \ts{25 May}{8:55--8:59}. The functor $\Gamma$ is left exact and fails to be right exact because of examples like \ref{ex:exp}. Its derived functors measure the failure.

\emph{Locally constant objects.} $F$ is locally constant if there is an epimorphic family $U_i\to e$ such that each $F\times U_i$ is isomorphic, over $U_i$, to a sum of copies of $U_i$. This makes sense in any category with finite limits and sums. If $X$ is connected and locally simply connected, locally constant sheaves are covering spaces, and these form a category equivalent to $\pi_1(X,x)$-$\Set$ \ts{18 May}{7:24--7:26}. For a bad $X$, or for a topos, one gets an inverse system of groups in place of $\pi_1$.

\emph{Stacks.} $H^2$ with non-abelian coefficients is described by \emph{stacks}: rules assigning to each open $U$ a category $\mathcal F_U$, with restriction functors, such that both arrows and objects can be glued from local data. For objects, the gluing data consists of isomorphisms on double overlaps satisfying a cocycle condition on triple overlaps \ts{18 May}{7:31--7:46}. The standard example is $U\mapsto\Sh(U)$. He refers to Giraud's book for the details.

\subsection{Sober spaces}\label{sec:sober}

Can one recover $X$ from $\Sh(X)$? Not always. The sheaf condition involves only the ordered set $\cO(X)$, so two points contained in the same open sets cannot be told apart. But one can say precisely what is lost.

\begin{definition}
A space is \emph{irreducible} if it is non-empty and is not the union of two proper closed subsets. A point is \emph{generic} if its closure is the whole space. $X$ is \emph{sober} if every irreducible closed subset of $X$ has exactly one generic point.
\end{definition}

Uniqueness says there are no indistinguishable points. Existence says there are no missing points. Hausdorff spaces are sober, since their irreducible subsets are single points. So is $\Spec A$ for a commutative ring $A$, with the Zariski topology.

\begin{example}\label{ex:cofinite}
Let $X$ be an infinite set with the cofinite topology: the closed sets are $X$ and the finite sets. $X$ is irreducible and has no generic point, so it is not sober. This is essentially the set of complex points of an algebraic curve. Adjoining one point that lies in every non-empty open set gives a sober space.
\end{example}

He remarks that algebraic geometers before him, among them Zariski and Weil, were forced to add generic points in one way or another, and that sooner or later one is always led to replace $X$ by its sober completion \ts{18 May}{8:06} \ts{4 Jun}{1:59}. That completion $\widetilde X$ is the set of irreducible closed subsets of $X$, with open sets $\widetilde U=\{Y:Y\cap U\neq\emptyset\}$. The map $X\to\widetilde X$, $x\mapsto\overline{\{x\}}$, induces a bijection on open sets, so $\Sh(X)\simeq\Sh(\widetilde X)$.

\begin{definition}
A \emph{fibre functor} on $\cE$ is a functor $\varphi\colon\cE\to\Set$ that commutes with finite limits and arbitrary colimits.
\end{definition}

\begin{theorem}\label{thm:points}
If $X$ is sober, then $x\mapsto(F\mapsto F_x)$ is a bijection from $X$ to the set of isomorphism classes of fibre functors on $\Sh(X)$.
\end{theorem}
\begin{proof}
Let $\varphi$ be a fibre functor. For $U$ open, $U\to e$ is a monomorphism, so $\varphi(U)\subseteq\varphi(e)=\{*\}$. So $\varphi(U)$ is either empty or a point. Say $U$ is \emph{seen} if it is a point. Because $\varphi$ is left exact, $U\cap V$ is seen if and only if both $U$ and $V$ are. Because $\varphi$ preserves colimits, $\bigcup U_i$ is seen if and only if some $U_i$ is.

Let $W$ be the union of all unseen open sets. It is the largest unseen open set. Put $Y=X\setminus W$. An open $U$ is seen if and only if $U\not\subseteq W$, that is, if and only if $U$ meets $Y$. $Y$ is non-empty because $X$ is seen. If $U_1$ and $U_2$ both meet $Y$, both are seen, so $U_1\cap U_2$ is seen and meets $Y$. So $Y$ is irreducible. Let $y$ be its unique generic point. Then $U$ meets $Y$ if and only if $y\in U$.

So $\varphi$ and the stalk functor at $y$ agree on open subsets of $X$, compatibly with inclusions. Every sheaf $F$ is a colimit of open sets: the colimit runs over pairs $(U,s)$ with $s\in F(U)$. Both functors preserve colimits, so they are isomorphic. Finally, distinct points of a sober space have distinct closures, so they are separated by an open set and have non-isomorphic stalk functors.
\end{proof}

The space itself is recovered too, because the open subsets of $X$ are the subobjects of $e$, and $U$ contains $x$ if and only if the fibre functor at $x$ sees $U$. The proof above appears in outline at \ts{18 May}{8:08--8:21}. Its three ingredients are used over and over, so keep them in mind: \emph{subobjects of $e$ go to subobjects of a point}; \emph{left exactness and cocontinuity control intersections and unions}; \emph{everything is a colimit of generators}.

\begin{theorem}\label{thm:maps}
Let $Y$ be sober. Then $f\mapsto f^*$ gives a bijection between continuous maps $X\to Y$ and isomorphism classes of functors $\Sh(Y)\to\Sh(X)$ that commute with finite limits and arbitrary colimits.
\end{theorem}
\begin{proof}
Given such a functor $\Phi$, each $x\in X$ gives a fibre functor $G\mapsto\Phi(G)_x$ on $\Sh(Y)$. By Theorem~\ref{thm:points} it is the stalk functor at a unique point $f(x)$. For $V\subseteq Y$ open, $\Phi(V)$ is a subobject of $e$, so it is an open subset of $X$, and $x\in\Phi(V)$ if and only if $f(x)\in V$. So $\Phi(V)=f^{-1}(V)$ and $f$ is continuous. Now $\Phi$ and $f^*$ agree on open sets of $Y$ and preserve colimits, so they are isomorphic.
\end{proof}

\subsection{Maps between maps}\label{sec:spec}

The functors $f^*$ and $g^*$ attached to two continuous maps are objects of a category, so one may ask for natural transformations between them. For Hausdorff spaces there are none except identities, which is why classical topology never noticed. In general the answer is as follows. A point $y$ is a \emph{specialisation} of $x$ if $y\in\overline{\{x\}}$, equivalently if every open set containing $y$ contains $x$.

\begin{proposition}\label{prop:spec}
Let $x,y\in X$. If $y$ is a specialisation of $x$ there is exactly one natural transformation from the stalk functor at $y$ to the stalk functor at $x$. Otherwise there is none.
\end{proposition}
\begin{proof}
Let $\alpha$ be a natural transformation. For $U$ open, $\alpha_U$ is a map from $U_y$ to $U_x$, and these are points or empty. So $y\in U$ implies $x\in U$. If $s\in F(U)$ with $y\in U$, view $s$ as a map $U\to F$. Naturality forces $\alpha_F(s_y)=s_x$. This proves uniqueness and gives the formula. Conversely, if $y$ is a specialisation of $x$ then $s_y\mapsto s_x$ is well defined and natural.
\end{proof}

In particular a stalk functor on $\Sh(X)$ has no automorphism except the identity. More generally there is at most one natural transformation $g^*\to f^*$, and there is one if and only if $g(x)$ is a specialisation of $f(x)$ for every $x$ \ts{25 May}{11:01--11:04}. On 30~May he proves the proposition by a different method, representing the stalk functor at $y$ by the inverse system of neighbourhoods of $y$. This is a \emph{pro-object} of $\cO(X)$, and he advertises the technique as the way to find the points of most topoi \ts{30 May}{0:13--0:26}.

\begin{remark}[Direction of arrows]\label{rem:dir}
A morphism between $f$ and $g$ could be defined as a transformation $f^*\to g^*$ or as one $f_*\to g_*$. By adjunction, $f_*\to g_*$ is the same as $g^*\to f^*$, so the two choices are opposite. Grothendieck, after some hesitation at the board, chooses $f_*\to g_*$ \ts{25 May}{10:43}. Most authors today choose $f^*\to g^*$. So his category of points of a topos is the \emph{opposite} of his category of fibre functors, and the opposite of what current books call the category of points. When a statement below seems to point the wrong way compared with a textbook, this is the reason.
\end{remark}

\subsection{The definition}\label{sec:def}

He first gives the definition in words \ts{25 May}{8:37}: a topos is a category that shares the exactness properties of the category of sets, in so far as these involve arbitrary direct limits and finite inverse limits, and that has a small set of generators. A set $C$ of objects \emph{generates} $\cE$ if a map $u$ is an isomorphism as soon as $\Hom(Z,u)$ is bijective for every $Z\in C$. For $\Sh(X)$ the open sets generate.

This is vague, since there is no list of all exactness properties. Giraud supplied a short list that implies the rest.

\begin{definition}[Topos, following Giraud]\label{def:topos}
A \emph{topos} is a category $\cE$ such that
\begin{enumerate}[label=(\alph*)]
\item $\cE$ has finite limits;
\item $\cE$ has all small sums, and they are \emph{disjoint} (for $i\ne j$ the fibre product $X_i\times_XX_j$ over the sum $X=\coprod X_i$ is initial, and each $X_i\to X$ is a monomorphism) and \emph{universal} (preserved by every base change $X'\to X$);
\item equivalence relations are \emph{effective} and \emph{universal}: each equivalence relation $R\rightrightarrows X$ has a quotient $Y$, with $R=X\times_YX$, preserved by base change; and every epimorphism is the quotient of its kernel pair;
\item $\cE$ has a small set of generators, and the sets $\Hom(X,Y)$ are small.
\end{enumerate}
\end{definition}

The clause on epimorphisms in (c) and the remark on size in (d) are often stated separately, and he is uncertain at the board about the exact form of (c) \ts{25 May}{8:50--8:54}. Here is what the axioms rule out.

\begin{itemize}
\item \emph{Groups} fail (b): in $\Grp$ the sum is the free product, and sums are not universal.
\item \emph{Abelian groups} fail (b): the initial and final objects coincide. In a topos any object with a map to $\emptyset$ is itself initial, so a topos with $\emptyset\cong e$ has only one object up to isomorphism.
\item \emph{Topological spaces} fail (c): a continuous bijection may be an epimorphism and a monomorphism without being an isomorphism.
\item \emph{Finite sets} satisfy (a) and (c) but do not have infinite sums.
\end{itemize}

\begin{theorem}[Giraud]\label{thm:giraud}
For a category $\cE$ the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\cE$ is a topos in the sense of Definition~\ref{def:topos}.
\item There are a small category $\cC$ and a fully faithful functor $i\colon\cE\to\hC$ having a left exact left adjoint $a\colon\hC\to\cE$.
\item $\cE$ is equivalent to the category of sheaves on a small site.
\end{enumerate}
\end{theorem}

Sites are defined in Section~\ref{sec:sites}. The implication (ii)$\Rightarrow$(i) is the principle of Section~\ref{sec:yoga} in its final form. The properties hold in $\Set$, so they hold in $\hC$, where limits and colimits are computed one object at a time. To compute a colimit in $\cE$, apply $i$, take the colimit in $\hC$, and apply $a$. Since $a$ preserves finite limits and all colimits, any exactness property of the admissible type passes from $\hC$ to $\cE$.

For (i)$\Rightarrow$(ii), take $\cC$ to be the full subcategory on a small set of generators, and $i(X)=\Hom(-,X)|_\cC$. Condition (ii) is the one to remember: \emph{a topos is a left exact localisation of a category of presheaves}. He calls the choice of $\cC$ large, and compares it later to choosing generators for a group \ts{25 May}{9:46--9:54}.

\begin{proposition}\label{prop:repE}
Let $\cE$ be a topos. A functor $P\colon\cE\op\to\Set$ is representable if and only if it turns colimits into limits. Therefore $\cE$ has all limits, internal Homs $\sHom(X,Y)$ and power objects $P(X)$. And a functor from $\cE$ to a topos $\cF$ has a right adjoint if and only if it commutes with colimits.
\end{proposition}
\begin{proof}
The first statement is Lemma~\ref{lem:rep}. For limits, $Z\mapsto\lim\Hom(Z,X_i)$ turns colimits into limits. For $\sHom$, the functor $Z\mapsto\Hom(Z\times X,Y)$ does so because $-\times X$ preserves colimits. For $P(X)$ one needs that $Z\mapsto\{\text{subobjects of }Z\times X\}$ turns colimits into limits, which is an exactness property true in $\Set$. If $\Phi$ commutes with colimits, then $Z\mapsto\Hom(\Phi Z,Y)$ turns colimits into limits, and the representing object is the value of the right adjoint at $Y$.
\end{proof}

\begin{remark}[Lawvere and Tierney]\label{rem:lt}
In 1969--70 Lawvere and Tierney took the last proposition as a starting point: an \emph{elementary topos} is a category with finite limits, internal Homs and an object classifying subobjects. No infinite operations occur. The topic comes up twice, once when Grothendieck asks the audience for the precise axioms \ts{25 May}{10:01--10:04}, and once when a member of the audience explains them \ts{12 Jul}{4:22--4:25}. He is impressed that the exactness properties can be squeezed out of so little. The relation is what the room guessed on 25~May: a topos in his sense is the same as an elementary topos that has small sums, small Hom-sets and a small set of generators. His objection to taking $\sHom$ and $P$ as primitive is that inverse images do not preserve them, so they are unsuited to the notion of structure he wants \ts{12 Jul}{4:25:44}.
\end{remark}

\subsection{Examples}\label{sec:examples}

\begin{example}[Empty and one-point topoi]
$\Sh(\emptyset)$ is the category with one object and one arrow, up to equivalence. $\Sh(\text{point})=\Set$. See Remark~\ref{rem:two}.
\end{example}

\begin{example}[Spaces with a group action]\label{ex:XG}
Let a discrete group $G$ act on $X$. Let $\Sh(X,G)$ be the category of étale spaces over $X$ with an action of $G$ covering the action on $X$. Limits and colimits are those of the underlying sheaves, so $\Sh(X,G)$ is a topos. It mixes the topology of $X$ with the algebra of $G$ \ts{25 May}{9:18--9:21}. Its cohomology is equivariant cohomology, which he had studied in the Tôhoku paper.

If $G$ acts freely and every point has a neighbourhood disjoint from its translates, then $\Sh(X,G)\simeq\Sh(X/G)$. If the action is bad, $X/G$ may be a useless space, for instance one in which only two sets are open, while $\Sh(X,G)$ is still a good topos. This is the argument that quotients should be taken among topoi \ts{18 May}{7:52}. He mentions moduli problems, where one meets exactly this situation \ts{30 May}{0:45}.
\end{example}

\begin{example}[The classifying topos of a group]\label{ex:BG}
Take $X$ to be a point. $\Sh(\text{point},G)$ is the category of $G$-sets, denoted $BG$. Its final object is the point with trivial action. So for a $G$-set $S$
\[\Gamma(S)=\Hom(e,S)=S^G,\]
the invariants. Abelian group objects are $G$-modules, and the cohomology of the topos $BG$ is group cohomology $H^i(G,M)$. That is the cohomology of the classical classifying space, but here the space is canonical and involves no choices up to homotopy \ts{25 May}{9:21--9:26}. The construction also works for a group object $G$ in any topos $\cE$ in place of $\Set$. This is how classifying spaces of topological groups enter \ts{25 May}{10:13--10:22}.
\end{example}

\begin{proposition}
If $G\neq1$, then $BG$ is not equivalent to $\Sh(X)$ for any space $X$.
\end{proposition}
\begin{proof}
The forgetful functor $\omega\colon BG\to\Set$ commutes with all limits and colimits, so it is a fibre functor. It is represented by $G$ acting on itself by translation: $\omega(S)=\Hom_G(G,S)$. By Yoneda $\Aut(\omega)\cong\Aut_G(G)\op\cong G$. But by Theorem~\ref{thm:points} and Proposition~\ref{prop:spec}, applied to the sober completion of $X$, a fibre functor on $\Sh(X)$ has only the trivial automorphism.
\end{proof}

So $BG$ has a point with symmetries. This is the most important new phenomenon: \emph{points of a topos may have automorphisms}. In $\Sh(X,G)$ with $X$ sober, the isomorphism classes of points are the orbits of $G$ in $X$, and the automorphism group of the point over $x$ is the stabiliser $G_x$ \ts{25 May}{9:41} \ts{30 May}{0:50--0:52}. Nothing is lost by passing to the quotient. This is the germ of the modern notion of orbifold and of quotient stack.

\begin{example}[Presheaf topoi]\label{ex:presheaf}
For any small category $\cC$, the category $\hC$ of functors $\cC\op\to\Set$ is a topos. The representable functors generate it. All limits and colimits are computed objectwise, so $\hC$ has \emph{all} the exactness properties of $\Set$, including those with infinite limits. A group is a category with one object, and $BG$ is the resulting presheaf category. Simplicial sets are another example, with $\cC$ the category of finite non-empty ordered sets. Here $\Gamma(F)=\lim F$, and the cohomology of $\hC$ gives the higher derived functors of the inverse limit \ts{30 May}{0:55--0:58}.
\end{example}

\subsection{Morphisms}\label{sec:morphisms}

Theorem~\ref{thm:maps} tells us what a continuous map between topoi must be.

\begin{definition}
A \emph{morphism of topoi} $f\colon\cE\to\cF$ is a pair of adjoint functors $f^*\colon\cF\to\cE$ (on the left) and $f_*\colon\cE\to\cF$ (on the right) with $f^*$ left exact.
\end{definition}

It is enough to give $f^*$, provided it commutes with finite limits and all colimits. The right adjoint exists by Proposition~\ref{prop:repE}. The direction of $f$ is that of $f_*$. The morphisms from $\cE$ to $\cF$ are the objects of a category $\Homtop(\cE,\cF)$, in which the arrows $f\to g$ are the transformations $f_*\to g_*$ (Remark~\ref{rem:dir}). Topoi therefore form a \emph{2-category}: objects, morphisms, and morphisms between morphisms \ts{25 May}{10:47--10:53}.

\begin{example}[The map to a point]
Let $\cE$ be a topos. A morphism $p\colon\cE\to\Set$ is given by a functor $p^*\colon\Set\to\cE$ preserving finite limits and all colimits. It must send the one-point set to $e$, and a set $I$, which is a sum of $I$ points, to $I_\cE=\coprod_Ie$. So there is exactly one such morphism, up to unique isomorphism. $\Set$ is the final topos, $p^*$ is the constant sheaf functor and $p_*(X)=\Hom(e,X)=\Gamma(X)$ \ts{30 May}{1:15--1:21}. For any $f\colon\cE\to\cF$ the derived functors $R^if_*$ are therefore a relative version of cohomology.
\end{example}

\begin{example}[Points]
A \emph{point} of $\cE$ is a morphism $\Set\to\cE$. By definition $p^*$ is then a fibre functor.
\end{example}

\begin{example}
A homomorphism $\phi\colon H\to G$ of groups gives a morphism $BH\to BG$, whose inverse image regards a $G$-set as an $H$-set. A functor $u\colon\cC\to\cC'$ between small categories gives $\hC\to\widehat{\cC'}$, whose inverse image is composition with $u$ \ts{30 May}{0:58--1:02}.
\end{example}

\begin{example}[Sums]
For topoi $\cE_i$ the product category $\prod\cE_i$ is a topos, and a functor into a product is a family of functors. So $\Homtop(\prod\cE_i,\cF)\simeq\prod\Homtop(\cE_i,\cF)$. That is, the product of the categories is the \emph{sum} of the spaces \ts{30 May}{1:38--1:42}.
\end{example}

\subsection{The points of a presheaf topos}\label{sec:presheaftopoi}

For $c\in\cC$, evaluation $F\mapsto F(c)$ is a fibre functor on $\hC$. It commutes with \emph{all} limits. Which others are there?

\begin{proposition}\label{prop:presheafpts}
The fibre functors on $\hC$ are the filtering colimits of evaluations. With his convention on arrows, the category of points of $\hC$ is $\Pro(\cC)$, the category of filtering inverse systems in $\cC$.
\end{proposition}
\begin{proof}
A filtering colimit of evaluations preserves colimits, and it preserves finite limits because filtering colimits do. Conversely let $\varphi$ be a fibre functor and $A(c)=\varphi(h_c)$, a covariant functor of $c$. Consider the category $\mathcal I$ of pairs $(c,a)$ with $a\in A(c)$, an arrow $(c,a)\to(c',a')$ being a map $c\to c'$ carrying $a$ to $a'$. Each such pair gives a map $F(c)=\Hom(h_c,F)\to\varphi(F)$, $s\mapsto\varphi(s)(a)$, so there is a map $\colim_{\mathcal I\op}F(c)\to\varphi(F)$. For $F=h_d$ it is bijective, by Yoneda, and both sides commute with colimits in $F$. So it is an isomorphism.

It remains to see that $\mathcal I\op$ is filtering, and here left exactness enters. $\mathcal I$ is non-empty: the final presheaf $e$ is covered by representables, $\varphi(e)$ is a point, and so some $\varphi(h_c)\ne\emptyset$. Given $(c,a)$ and $(c',a')$, we have $(a,a')\in\varphi(h_c\times h_{c'})$. Cover $h_c\times h_{c'}$ by representables. Then $(a,a')$ comes from some $b\in\varphi(h_d)$ with maps $d\to c$, $d\to c'$, so $(d,b)$ maps to both. Two parallel arrows are treated in the same way using their equaliser in $\hC$.
\end{proof}

\begin{definition}
A point $p$ is \emph{essential} if $p^*$ commutes with all limits. Equivalently, $p^*$ has a left adjoint $p_!$.
\end{definition}

He asserts that the essential points of $\hC$ are the direct factors (retracts) of the evaluations at objects of $\cC$, so if every idempotent in $\cC$ splits, one recovers $\cC$ from the topos $\hC$ as the category of essential points \ts{4 Jun}{2:33}.

Which topoi are presheaf topoi? He remarks that $\hC$ has all exactness properties of $\Set$, and asserts a converse \ts{25 May}{10:09} \ts{30 May}{1:26}. Two properties with infinite limits should suffice: that the constant sheaf functor $\Set\to\cE$ commute with infinite products, which expresses local connectedness, and that products of epimorphisms be epimorphisms, which resembles total disconnectedness. Six weeks later he says that he has more or less convinced himself of this, without a proof \ts{12 Jul}{5:02}. I have not found it stated in this form elsewhere and leave it as he does. The following criterion, in the same spirit, has a short proof.

\begin{theorem}\label{thm:presheaf}
A topos $\cE$ is equivalent to $\hC$ for some small $\cC$ if and only if it has enough essential points, that is, if the functors $p^*$, for $p$ an essential point, are jointly conservative.
\end{theorem}
\begin{proof}
Evaluations are jointly conservative on $\hC$. Conversely, for an essential point $p$ put $T_p=p_!(\text{point})$. Then
\[\Hom(T_p,F)=\Hom(\text{point},p^*F)=p^*F.\]
So $\Hom(T_p,-)$ commutes with colimits, and these functors are jointly conservative. Let $\cC\subseteq\cE$ be the full subcategory of the $T_p$. It is essentially small: given an epimorphism $\coprod G_i\to T_p$ from a sum of generators, the identity of $T_p$ lifts to some $G_i$ because $\Hom(T_p,-)$ commutes with colimits, so $T_p$ is a retract of a generator.

Let $N\colon\cE\to\hC$, $N(F)=\Hom(-,F)|_\cC$. It commutes with all limits and colimits and is conservative. It has a left adjoint $L$, which sends $h_T$ to $T$. The unit $\id\to NL$ is an isomorphism on representables. Both sides commute with colimits, so it is an isomorphism. By the triangle identity $N$ turns the counit $LN\to\id$ into an isomorphism, and $N$ is conservative. So $L$ and $N$ are inverse equivalences.
\end{proof}

\begin{proposition}\label{prop:poset}
$\hC$ is equivalent to $\Sh(X)$ for some space $X$ if and only if $\cC$ is a preordered set, that is, has at most one arrow between any two objects.
\end{proposition}
\begin{proof}
$\cC$ embeds fully in the opposite of the category of fibre functors of $\hC$. If $\hC\simeq\Sh(X)$ there is at most one transformation between two of these, by Proposition~\ref{prop:spec}. Conversely, let $\cC$ be a preordered set. Take as open sets the subsets closed downwards. The smallest open set containing $x$ is $D_x=\{y:y\le x\}$, and $D_x\subseteq D_y$ if and only if $x\le y$. A sheaf is determined by its values on the basis of sets $D_x$, and the sheaf condition for these is empty: if a family of $D_{x_i}$ covers $D_x$, one of them contains $x$ and so equals $D_x$. So sheaves are arbitrary presheaves on $\cC$.
\end{proof}

This is worked out in \ts{4 Jun}{2:28--2:55}. The sober spaces for which it happens are those in which points with a smallest neighbourhood are plentiful. It delimits the common ground of topology and category theory: spaces on one side, small categories on the other, and partially ordered sets in the middle.

\begin{center}
\begin{tikzcd}[row sep=small,column sep=large]
& \text{topoi} &\\
\text{(sober) spaces}\arrow[ur,hook] && \text{small categories}\arrow[ul,"\cC\mapsto\hC"']\\
& \text{ordered sets}\arrow[ul,hook]\arrow[ur,hook] &
\end{tikzcd}
\end{center}

\subsection{A small topos by hand: directed graphs}\label{sec:graphs}

This example is mine, not his. It is small enough to compute everything defined so far, and it is neither a space nor a group.

Let $\cC$ have two objects $V$ and $E$, and besides the identities two arrows $s,t\colon V\to E$. A presheaf $G$ on $\cC$ is a pair of sets with two maps $G(E)\rightrightarrows G(V)$, that is, a directed graph with vertices $G(V)$ and edges $G(E)$, loops and multiple edges being allowed. The representable $h_V$ is a single vertex, and $h_E$ is a single edge with two distinct ends.

\emph{Sections.} The final object $e$ is a vertex with one loop. So $\Gamma(G)=\Hom(e,G)$ is the set of loops of $G$, not the set of vertices.

\emph{Subobject classifier.} $P(e)(V)$ is the set of subgraphs of $h_V$, which has two elements, $\emptyset$ and $h_V$. $P(e)(E)$ is the set of subgraphs of $h_E$, which has five: nothing, the source alone, the target alone, both ends, and everything. So $P(e)$ is the graph
\[\begin{tikzcd}[column sep=huge]
0\arrow[loop left]\arrow[r,bend left=20] & 1\arrow[l,bend left=20]\arrow[loop right]\arrow[loop,out=120,in=60,distance=2em]
\end{tikzcd}\]
A subgraph $A\subseteq G$ is classified by a map $G\to P(e)$. It records which vertices are in $A$, and for an edge with both ends in $A$ which of the two loops at $1$ applies: the edge is in $A$ or it is not. So in this topos there are more than two truth values, and a subobject need not have a complement.

\emph{Points.} The only fibre functors are the evaluations at $V$ and at $E$, by Proposition~\ref{prop:presheafpts}, since a filtering system in so small a category is essentially constant. Between them there are \emph{two} transformations, source and target. So the space has two points and two different ways to specialise one to the other. By Proposition~\ref{prop:poset} it is not a topological space.

\emph{Open and closed.} The subobjects of $e$ are $\emptyset$, the bare vertex, and $e$. So there is one non-trivial open part, containing the point $V$, and the complementary closed part contains the point $E$. The four subtopoi are the empty one, these two, and the whole. The subtopos at $V$ consists of the graphs with exactly one edge from each vertex to each vertex. The subtopos at $E$ consists of the graphs with exactly one vertex.

\emph{Cohomology.} For an abelian group object $M$, $\Gamma(M)$ is the kernel of $s-t\colon M(E)\to M(V)$. Its derived functors are
\[H^0(M)=\Ker(s-t),\qquad H^1(M)=\coker(s-t),\qquad H^i(M)=0\ (i\ge2).\]
For a constant object $A$ we have $s=t=\id$, so $H^0=H^1=A$. This is the cohomology of a \emph{circle}. The fundamental group agrees. A graph is locally constant precisely when $s$ and $t$ are bijective, and then it amounts to the set $G(V)$ with the permutation $ts^{-1}$. So the locally constant objects are the sets with an action of $\Z$. The topos of directed graphs is a circle made of two points.

\subsection{A wild quotient}\label{sec:wild}

Here, also as an addition, is what Example~\ref{ex:XG} says in the most famous bad case. Let $\Z$ act on the circle $S^1$ by rotation through an irrational angle. Every orbit is dense, so the quotient space $S^1/\Z$ has only two open sets, and ordinary topology sees nothing in it.

The topos $\Sh(S^1,\Z)$ has as its points, up to isomorphism, the orbits, and as the action is free they have no automorphisms. Still, it is not the topos of a space. Its open parts are the invariant open subsets of $S^1$, and there are only two, while a space whose topos has more than one point must have more open sets than that. Its cohomology with constant coefficients is the equivariant cohomology of $S^1$. That is the cohomology of $(S^1\times\R)/\Z$, where $\Z$ acts freely on both factors. This is a torus, so
\[H^1(\Sh(S^1,\Z),\Z)\cong\Z^2.\]
So the topos contains the information that the space $S^1/\Z$ has lost. This is the example that later became central to Connes' non-commutative geometry, where it is described by an algebra of operators instead of a topos.

\subsection{More adjoints: the shrieks}\label{sec:shriek}

For a morphism $f$ the functor $f^*$ has a right adjoint $f_*$. Occasionally there is more.
\[f_!\;\dashv\;f^*\;\dashv\;f_*\;\dashv\;f^!\]
The functor $f_!$ exists if and only if $f^*$ commutes with infinite products, and $f^!$ exists if and only if $f_*$ commutes with colimits.

\begin{example}
For $u\colon\cC\to\cC'$ and the induced morphism $\hC\to\widehat{\cC'}$, all of $u_!\dashv u^*\dashv u_*$ exist. If $\cC\subset\cC'$ is the inclusion of the ordered sets with at most $n+1$ elements in all finite non-empty ones, $u^*$ truncates a simplicial set at dimension $n$, $u_!$ gives the $n$-skeleton and $u_*$ the $n$-coskeleton \ts{30 May}{1:02}.
\end{example}

\begin{example}[Extension by the empty set and by zero]
Let $j\colon U\to X$ be an open inclusion. For sheaves of sets, $j_!F$ has stalk $F_x$ at $x\in U$ and \emph{empty} stalk elsewhere. For abelian sheaves the left adjoint of $j^*$ is extension by \emph{zero}. So $j_!$ depends on whether one works with sets or abelian groups, though $j^*$ and $j_*$ do not \ts{4 Jun}{3:52--4:02}. For a closed inclusion $i$ and abelian sheaves, $i^!F$ is the subsheaf of sections supported in the closed set, and its derived functors are local cohomology \ts{4 Jun}{3:49--3:52}.
\end{example}

\begin{caution}[Correction: the functor $f^!$ for sheaves of sets]
In answering a question on 4~June he suggests, saying that he is not sure, that for sheaves of \emph{sets} the functor $f^!$ exists only in a trivial case, apparently when $f$ is an isomorphism \ts{4 Jun}{4:05--4:07}. That is too pessimistic. If $\cC$ has a final object $t$, then $\Gamma(F)=\Hom(h_t,F)=F(t)$ on $\hC$. This commutes with all colimits, so $p\colon\hC\to\Set$ has all four functors. For simplicial sets $p_*$ takes a simplicial set to its vertices, and $p^!(S)$ is the simplicial set with $p^!(S)_n=S^{n+1}$. Another example is the spectrum of a local ring mapped to a point: a neighbourhood of the closed point is everything, so $\Gamma$ is a stalk functor. Such morphisms are now called \emph{local} and were studied by Johnstone and Moerdijk (1989).
\end{caution}

\subsection{Localisation, and coverings of a classifying topos}\label{sec:local}

For an object $X$ of a topos $\cE$, the category $\cE/X$ is a topos, and there is a morphism $j\colon\cE/X\to\cE$ with $j^*(Y)=Y\times X$ and $j_!(Y\to X)=Y$. By \eqref{eq:slice}, in the case of spaces $\cE/X$ is the étale space $X$ itself. So he proposes to think of every object $X$ of $\cE$ as a space in its own right, étale over $\cE$ \ts{25 May}{10:25--10:27}. Such a $j$ is called a \emph{localisation morphism}. The next example shows that it can look quite unlike an open inclusion.

\begin{proposition}\label{prop:BH}
Let $H$ be a subgroup of $G$. Then $BG/(G/H)\simeq BH$, and under this equivalence the localisation morphism $BG/(G/H)\to BG$ is the morphism induced by $H\subseteq G$.
\end{proposition}
\begin{proof}
Let $\pi\colon S\to G/H$ be a map of $G$-sets. The fibre $S_0$ over the coset $H$ is stable under $H$. In the other direction, to an $H$-set $T$ associate $G\times^HT$, the quotient of $G\times T$ by $(gh,t)\sim(g,ht)$, which maps to $G/H$ by $(g,t)\mapsto gH$. The map $G\times^HS_0\to S$, $(g,s)\mapsto gs$, is bijective because it is so over each coset, and the fibre of $G\times^HT$ over $H$ is $T$. For a $G$-set $Z$, the fibre of $Z\times G/H$ over the coset $H$ is $Z$ with its action restricted to $H$, which is the second statement.
\end{proof}

So the inclusion $H\subset G$ gives a map $BH\to BG$ that is a \emph{covering} with fibre $G/H$. In the example of a nice connected space $Z$ with $\pi_1(Z,z)=G$, one has
\[BG\simeq\{\text{covering spaces of }Z\},\quad S\mapsto\widetilde Z\times^GS,\]
where $\widetilde Z$ is the universal covering. The subgroup $H$ corresponds to a covering $Z'\to Z$ with $\pi_1(Z')=H$, and the proposition says that the coverings of $Z$ lying over $Z'$ are the coverings of $Z'$ \ts{4 Jun}{3:22--3:36}. That is the Galois theory of covering spaces, with the space removed.

\begin{caution}[Correction: non-injective homomorphisms]
He says twice that he expects $BG'\to BG$ to be a localisation morphism for \emph{any} homomorphism $\phi\colon G'\to G$, though he has only written down the injective case, and leaves the general case as an exercise \ts{4 Jun}{3:01} \ts{4 Jun}{3:39}. In fact it is one if and only if $\phi$ is injective. A point of $\cE/X$ is a point $p$ of $\cE$ together with an element of $p^*X$, and its automorphisms are the automorphisms of $p$ that fix the element. So a localisation morphism induces \emph{injections} on automorphism groups of points. For $BG'\to BG$ the map induced on the automorphisms of the standard point is $\phi$ itself. For instance, $BG'\to B1=\Set$ is not a localisation when $G'\ne1$: every $\Set/X$ is $\Sh$ of a discrete space, and $BG'$ is not spatial.
\end{caution}

\begin{exercise}
Let $N$ be a normal subgroup of $G$. Describe the inverse and direct image functors of $BG\to B(G/N)$, and check that the direct image of a $G$-module $M$ is $M^N$. (The spectral sequence of a composite functor then relates the cohomology of $G$, $N$ and $G/N$. He alludes to it at \ts{25 May}{9:28}.)
\end{exercise}
\newpage
\section{Sites}\label{sec:sites}
\begin{guide}
The end of \textbf{4 June} (from 4:10), \textbf{6 June}, and the last twenty-five minutes of \textbf{11 July} \ts{11 Jul}{7:10--7:36}. The session of 6~June is the shortest of the course and its transcription is one of the roughest in the first half: several passages are garbled. The mathematics is standard, and I have filled it in from the usual accounts.
\end{guide}

\subsection{Why another definition?}

He distinguishes the \emph{important geometric notion}, which is the topos, from the \emph{important technical notion}, which is the site \ts{30 May}{0:06}. A site is a presentation of a topos. He makes the comparison with groups precise \ts{6 Jun}{4:42}: a small category $\cC$ plays the part of generators, and a \emph{topology} on $\cC$ plays the part of relations. One group has many presentations. One topos has many sites. One computes with the presentation, but the object of interest is what it presents.

The starting point is the word ``locally''. A property holds locally on a space $X$ if it holds on the members of some open covering. In algebra one meets the same way of speaking with other operations in place of restriction to an open set. For instance, let $G$ be an algebraic group over a field $k$ and let $P$ be a variety on which $G$ acts, such that over some extension $k'$ of $k$ the action becomes simply transitive on a non-empty set of points. It is natural to say that $P$ is ``locally trivial'', with extensions of fields as coverings \ts{4 Jun}{4:14--4:18}. To make sense of this one needs only a category and a notion of when a family of arrows $X_i\to X$ covers $X$.

\subsection{Topologies}

\begin{definition}
Let $\cC$ be a category with fibre products. A \emph{pretopology} on $\cC$ assigns to each object $X$ a collection of families $(X_i\to X)$, called \emph{covering families}, such that
\begin{enumerate}[label=(\arabic*)]
\item (base change) if $(X_i\to X)$ covers $X$ and $X'\to X$ is any map, then $(X_i\times_XX'\to X')$ covers $X'$;
\item (transitivity) if $(X_i\to X)$ covers $X$ and $(X_{ij}\to X_i)_j$ covers $X_i$ for each $i$, then $(X_{ij}\to X)_{i,j}$ covers $X$;
\item isomorphisms are covering families.
\end{enumerate}
\end{definition}

Different pretopologies may give the same notion of ``locally''. If every member of a covering family factors through a member of a second family, the second should also count as covering. Giraud found a neat way to build this in.

\begin{definition}
A \emph{sieve} on $X$ is a subobject $R\subseteq h_X$ in $\hC$. In other words, it is a set of arrows with target $X$ such that if $u\in R$ then $uv\in R$ for every composable $v$. A \emph{topology} on $\cC$ assigns to each $X$ a set $J(X)$ of \emph{covering sieves} such that
\begin{enumerate}[label=(\arabic*)]
\item if $R\in J(X)$ and $f\colon X'\to X$, then $f^{-1}R=\{v:fv\in R\}\in J(X')$;
\item if $R\in J(X)$ and $R'$ is a sieve on $X$ with $f^{-1}R'\in J(X')$ for all $f\colon X'\to X$ in $R$, then $R'\in J(X)$;
\item $h_X\in J(X)$.
\end{enumerate}
A category with a topology is a \emph{site}.
\end{definition}

A family $(X_i\to X)$ generates a sieve, consisting of all arrows that factor through some $X_i$. Sieves need no fibre products. They also turn the sheaf condition into a formula with no indices.

\begin{definition}\label{def:sheafsite}
A presheaf $F$ on a site is a \emph{sheaf} if for every covering sieve $R\subseteq h_X$ the restriction map
\[F(X)=\Hom(h_X,F)\longrightarrow\Hom(R,F)\]
is bijective. It is \emph{separated} if these maps are injective.
\end{definition}

If $R$ is generated by $(X_i\to X)$ and fibre products exist, then $\Hom(R,F)$ is the set of families $(s_i)\in\prod F(X_i)$ that agree on all $X_i\times_XX_j$. So this is the condition we had before. Write $\Sh(\cC,J)$ for the category of sheaves.

\begin{example}
\begin{enumerate}[label=(\alph*)]
\item $\cO(X)$ with the usual open coverings. The sheaves are the sheaves on $X$.
\item Any $\cC$ with only the sieves $h_X$ covering. Every presheaf is a sheaf, and the topos is $\hC$.
\item Schemes over a base, with one of the Zariski, étale or flat topologies. The covering families are, respectively, families of open immersions, families of étale maps, and families of flat maps satisfying a finiteness condition, always jointly surjective. These are finer and finer, so there are fewer and fewer sheaves. The original purpose of SGA~4 was the cohomology of the second \ts{6 Jun}{4:55}.
\item Measurable subsets of $[0,1]$ up to null sets, with countable families covering when their union is of full measure. He gives this as an example of a topos with \emph{no points} \ts{12 Jul}{4:35--4:36}. A point would give a way of choosing, compatibly, one piece from every countable partition. It would therefore choose nested dyadic intervals of measure tending to zero, and their intersection is null.
\end{enumerate}
\end{example}

\begin{example}[Fields, and why extensions cover]\label{ex:galois}
Let $k$ be a field of characteristic different from $2$, and take the category of finite products of finite separable extensions of $k$, reversed, so that $k\to k'$ is regarded as a covering of $k$. (This is the étale site of $\Spec k$.) Choose a separable closure $\bar k$ with Galois group $\Gamma_k$. The sheaves are the sets with a continuous action of $\Gamma_k$. So the topos is a version of $B\Gamma_k$, and it has essentially one point, whose automorphism group is $\Gamma_k$.

For $a\in k^*$ consider the equation $y^2=a$. Its solutions form a sheaf $P_a$, with $P_a(k')=\{y\in k':y^2=a\}$, on which $\{\pm1\}$ acts. If $a$ is not a square then $P_a(k)=\emptyset$. But $P_a$ has a solution after the covering $k\to k(\sqrt a)$. So $P_a$ is a torsor under $\{\pm1\}$, locally trivial and not trivial, exactly like the double covering of the circle. $P_a$ and $P_b$ are isomorphic if and only if $a/b$ is a square, and one can show that every $\{\pm1\}$-torsor is some $P_a$. So
\[H^1(\Spec k,\{\pm1\})\cong k^*/(k^*)^2.\]
This is the situation he describes in general terms at the end of 4~June. Arithmetic questions about $k$ have become questions about coverings.
\end{example}

\subsection{The associated sheaf, without points}\label{sec:plus}

The last example shows why the construction of the associated sheaf by stalks cannot work in general. Here is the general one, which he presents on 6~June. For a presheaf $F$ let
\[(LF)(X)=\colim_{R\in J(X)}\Hom(R,F),\]
where covering sieves are ordered by reverse inclusion. The colimit is filtering, because the intersection of two covering sieves is covering. The sieve $h_X$ gives a natural map $F\to LF$.

\begin{theorem}\label{thm:plus}
\begin{enumerate}[label=(\alph*)]
\item $L\colon\hC\to\hC$ is left exact.
\item $LF$ is separated for every presheaf $F$.
\item If $F$ is separated, then $F\to LF$ is a monomorphism and $LF$ is a sheaf.
\item If $G$ is a sheaf, every map $F\to G$ factors uniquely through $F\to LF$.
\end{enumerate}
Therefore $a=L\circ L$ is left adjoint to the inclusion $\Sh(\cC,J)\subset\hC$, and it is left exact.
\end{theorem}
\begin{proof}
(a) $\Hom(R,-)$ commutes with limits, and filtering colimits commute with finite limits.

(b) Let $s,t\in LF(X)$ agree on a covering sieve $S$. Represent both by maps $\sigma,\tau\colon R\to F$ on a common covering sieve $R$. For each $f\colon X'\to X$ in $S$, the restrictions of $\sigma$ and $\tau$ to $f^{-1}R$ agree on some smaller covering sieve of $X'$. The set of arrows $f$ in $R$ with $\sigma(f)=\tau(f)$ is a sieve, and it is covering by axiom (2). So $s=t$.

(c) Injectivity of $F(X)\to LF(X)$ is the definition of separated. Now let $S$ be a covering sieve on $X$ and let $(s_f)_{f\in S}$ be a compatible family with $s_f\in LF(X_f)$. Each $s_f$ is represented by a map $\sigma_f\colon R_f\to F$ with $R_f$ a covering sieve on $X_f$. The composites $fg$ with $f\in S$ and $g\in R_f$ generate a sieve $T$ on $X$, covering by (2). Define $\sigma(fg)=\sigma_f(g)$. This does not depend on the way the arrow is written as $fg$: two expressions give elements of $F$ that have the same image in $LF$, and $F\to LF$ is injective. So $\sigma\colon T\to F$ defines the required section of $LF$ over $X$.

(d) Applying $L$ to $F\to G$ gives $LF\to LG=G$. For uniqueness, every section of $LF$ comes from $F$ locally, and $G$ is separated.
\end{proof}

So one application of $L$ makes a presheaf separated, and the second makes it a sheaf. Each half of the sheaf condition costs one step.

\begin{corollary}\label{cor:sitetopos}
$\Sh(\cC,J)$ is a topos for every small site $(\cC,J)$.
\end{corollary}

Indeed it satisfies (ii) of Theorem~\ref{thm:giraud}. The converse is the content of Giraud's theorem: every topos $\cE$ arises in this way. One takes for $\cC$ any small full subcategory that generates $\cE$, with families that are epimorphic in $\cE$ as coverings. Moreover the topologies on a given small $\cC$ correspond one to one to the full subcategories of $\hC$, closed under isomorphism, whose inclusion has a left exact left adjoint \ts{12 Jul}{0:16--0:17}. These are the \emph{subtopoi} of $\hC$. This last fact is what makes Section~\ref{sec:classifying} work.

A question from the floor asks whether there is a free topos, in line with the comparison to groups. The answer is yes \ts{6 Jun}{4:45}: $\hC$ is freely generated by $\cC$, and imposing that certain families become epimorphic gives $\Sh(\cC,J)$. The next result makes this exact.

\subsection{Maps into a topos given by a site}\label{sec:mapsite}

\begin{theorem}\label{thm:mapsite}
Let $(\cC,J)$ be a small site with finite limits, and let $\cE$ be a topos. Composition with $\cC\to\hC\xrightarrow{a}\Sh(\cC,J)$ gives an equivalence between
\begin{itemize}
\item inverse image functors $f^*\colon\Sh(\cC,J)\to\cE$ of morphisms $f\colon\cE\to\Sh(\cC,J)$, and
\item functors $A\colon\cC\to\cE$ that are left exact and send covering families to epimorphic families.
\end{itemize}
\end{theorem}
\begin{proof}[Sketch of proof]
A functor $A\colon\cC\to\cE$ extends uniquely to a functor $\widehat A\colon\hC\to\cE$ commuting with colimits, since every presheaf is canonically a colimit of representables. Its right adjoint is $Y\mapsto\Hom(A(-),Y)$. The point is that \emph{$\widehat A$ is left exact as soon as $A$ is}. When $\cE=\Set$ this follows as in Proposition~\ref{prop:presheafpts}: if $\cC$ has finite limits and $A$ preserves them, then the category of pairs $(c,a)$ with $a\in A(c)$ has finite limits, so its opposite is filtering, and $\widehat A(F)$ is a filtering colimit of the sets $F(c)$. For a general topos one argues in the same way locally, or embeds $\cE$ in presheaves and sheafifies. This gives the case of the trivial topology.

For the general case, $\widehat A$ factors through $a$ if and only if it inverts the inclusions $R\subseteq h_X$ of covering sieves. As $\widehat A$ is left exact, it sends $R\subseteq h_X$ to a monomorphism, with image the union of the images of the $A(X_i)\to A(X)$. So the condition is that covering families go to epimorphic families.
\end{proof}

He calls this essentially the only thing one has to know about morphisms and sites \ts{11 Jul}{7:33}. On the last day he returns to the fact in italics, and tells the room that he had recently tried to see whether it is general nonsense, valid for any reasonable category $\cE$. It is not. If it holds with $\cC$ a suitable small subcategory of $\cE$, then $\cE$ is a left exact localisation of $\hC$, and so it \emph{is} a topos \ts{12 Jul}{4:13--4:15}. This property could serve as another definition.

\begin{remark}
Without finite limits in $\cC$, ``left exact'' must be replaced by a condition called \emph{flatness}: the categories of pairs $(c,a)$ should be filtering, in a local sense. The result is usually called Diaconescu's theorem. For $\cC=G$ a group, Section~\ref{sec:torsors} shows that flat functors are torsors.
\end{remark}

\begin{example}\label{ex:zar}
Let $\cC$ be the category of affine schemes of finite type over $\Z$, which is the opposite of the category of finitely presented commutative rings. It has finite limits. We will see that a left exact functor $\cC\to\cE$ is the same as a commutative ring object in $\cE$. The theorem then reads: maps from $\cE$ to the \emph{Zariski topos} are the commutative rings in $\cE$ satisfying some extra conditions, one for each covering family. Working out the conditions is a good exercise. The answer is in Section~\ref{sec:rings}.
\end{example}
\newpage
\section{Algebraic structures as categories}\label{sec:algebra}
\begin{guide}
\textbf{20 June}, \textbf{27 June}, \textbf{2 July}, \textbf{10 July} and most of \textbf{11 July}. This is Grothendieck thinking aloud. The logical order is hard to hear, because he revises definitions as he goes. Useful places to start: his statement of the programme \ts{20 Jun}{5:13--5:21}, the summary in answer to a question \ts{2 Jul}{1:35--1:38}, the retraction that opens 10~July \ts{10 Jul}{3:32--3:42}, and the exchange about complete atomic Boolean algebras \ts{10 Jul}{3:46--4:11}. A reader interested mainly in topoi can read Sections \ref{sec:programme} to \ref{sec:finite} and go on to Section~\ref{sec:classifying}.
\end{guide}

\subsection{The programme}\label{sec:programme}

What is a \emph{kind} of algebraic structure? The traditional answer is a list of operations and axioms. But one kind of structure has many such descriptions. A group can be given by a multiplication with axioms asserting that inverses exist, or by three operations, or by the single operation $xy^{-1}$. Grothendieck looks for the object being described. His proposal is as follows.

\begin{itemize}
\item A kind of structure $T$ should make sense in \emph{every} category $\cC$ of a suitable type. So it assigns to each such $\cC$ the category $T(\cC)$ of structures of kind $T$ in $\cC$. For instance $T(\cC)$ might be the category of group objects of $\cC$.
\item It should be functorial: a functor $\cC\to\cC'$ of the suitable type should carry structures in $\cC$ to structures in $\cC'$.
\item It should be \emph{representable}: there should be a category $\cR$ containing a universal structure, such that
\begin{equation}\label{eq:rep}T(\cC)\simeq\sHom_\Delta(\cR,\cC),\end{equation}
the category of functors $\cR\to\cC$ of the suitable type.
\end{itemize}

Then $\cR$ \emph{is} the kind of structure, and an individual structure is a functor on it. This idea was Lawvere's in his thesis of 1963, for structures defined by operations and equations. The audience, which included people who knew that work well, points this out more than once, and Grothendieck says at the outset that he does not know what has been done \ts{20 Jun}{5:13}. His version differs in two ways. He allows other types of category than those with finite products. And he has a particular goal: when the categories are topoi, $\cR$ should itself be a topos, so that a kind of algebraic structure becomes a generalised \emph{space}. Relations between structures then become geometry, and a kind of structure acquires cohomology and homotopy groups \ts{20 Jun}{5:18--5:20}.

\subsection{Types of category}

Fix a class $D'$ of diagram shapes for limits and a class $D''$ of shapes for colimits. Let $\Delta$ (he also writes $\Cat_D$) denote the categories having limits of shapes in $D'$ and colimits of shapes in $D''$, with the functors that preserve them. One may also impose \emph{exactness properties} on the categories.

\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
$D'$ (limits)&$D''$ (colimits)&extra conditions&structures that make sense\\\midrule
finite products&none&none&groups, rings, lattices\\
finite&none&none&the same, and also categories\\
all small&none&none&infinitary versions\\
finite&all small&those of a topos&also torsors, fields, local rings\\
finite&finite&additive, abelian&modules, complexes\\
\bottomrule
\end{tabular}
\end{center}

These are 2-categories, and universal properties must be read accordingly. In particular a \emph{2-fibre product} of categories $\mathcal X\xrightarrow{f}\cS\xleftarrow{g}\mathcal Y$ has as objects the triples $(x,y,\alpha)$ with $\alpha\colon f(x)\cong g(y)$ a \emph{given} isomorphism. He explains at length why the naive fibre product, in which $f(x)=g(y)$, is the wrong notion. If one replaces the data by equivalent ones, the naive fibre product may even become empty \ts{20 Jun}{5:47--5:57}.

\begin{example}
Let $\cS$ be the category with two isomorphic objects $a,b$, and let $f$ and $g$ be the inclusions of $a$ and of $b$ from one-point categories. The naive fibre product is empty. The 2-fibre product has one object for each isomorphism $a\cong b$. If moreover $\Aut(a)=G$ and $a=b$, the 2-fibre product of the point with itself over the category with one object whose arrows are the elements of $G$, is the set $G$. This is the categorical form of $\Omega BG\simeq G$.
\end{example}

\paragraph{Exactness properties as inverted arrows.} He reduces every exactness property to one shape: a category $I$ in $\Delta$ and a set $\Sigma$ of arrows in $I$ are given, and $\cC$ \emph{has the property} if every functor $I\to\cC$ in $\Delta$ sends the arrows in $\Sigma$ to isomorphisms \ts{20 Jun}{5:24--5:30}.

\begin{example}
``Sums are universal.'' Let $I$ be generated, with its limits and colimits, by objects $X_j$ and $X'$ and an arrow $X'\to X=\coprod X_j$. In $I$ there is a canonical arrow $\coprod(X_j\times_XX')\to X'$. Let $\Sigma$ consist of this arrow. Then $\cC$ has the property if and only if sums in $\cC$ are universal \ts{20 Jun}{6:09--6:20}.
\end{example}

\subsection{Two universal problems}

Everything rests on two constructions, which he calls problem one and problem two \ts{20 Jun}{5:40} \ts{20 Jun}{6:21}.

\begin{description}
\item[Problem 1 (envelope).] Given a small category $J$, find $\widetilde J$ in $\Delta$ and $J\to\widetilde J$ such that $\sHom_\Delta(\widetilde J,\cC)\simeq\sHom(J,\cC)$ for all $\cC$ in $\Delta$. This freely adds the limits and colimits.
\item[Problem 2 (inverting arrows).] Given $\cR$ in $\Delta$ and a set $\Sigma$ of arrows in it, find $\cR\to\cR[\Sigma^{-1}]$ in $\Delta$, universal among functors in $\Delta$ that invert $\Sigma$. This freely imposes axioms.
\end{description}

\begin{proposition}\label{prop:env}
Let $\Delta$ be the categories with all small limits. For a small category $J$ the envelope is $\widetilde J=\sHom(J,\Set)\op$, with $j\mapsto\Hom(j,-)$.
\end{proposition}
\begin{proof}
Passing to opposite categories, we have to add colimits freely to $\cC=J\op$, and claim that $\hC=\sHom(J,\Set)$ is the answer. A functor $A\colon\cC\to\mathcal D$ into a category with colimits extends to $\widehat A(F)=\colim_{(c,s)}A(c)$, the colimit running over $s\in F(c)$. The extension preserves colimits because it has the right adjoint $d\mapsto\Hom(A(-),d)$, at least when Hom-sets are small. It is the only such extension, since every presheaf is the colimit of the representables over it \ts{2 Jul}{3:10--3:17}.
\end{proof}

For topoi, he says at first only that he hopes the constructions work \ts{20 Jun}{6:37}. The solutions of both problems turn out to be explicit. The envelope is a presheaf topos on the category obtained by adding finite limits. The inversion of arrows is a subtopos. We will see this in Section~\ref{sec:classifying}. For abelian categories he does not see how to describe the objects of the envelope of a single object \ts{12 Jul}{4:16}.\footnote{A description had in fact been given by Freyd in the 1960s, by iterating the category of finitely presented functors.}

\subsection{What counts as algebraic}\label{sec:algebraic}

If any object $\cR$ of $\Delta$ is allowed to define a kind of structure by \eqref{eq:rep}, the notion is almost tautological. He wants a definition by construction \ts{20 Jun}{8:10} \ts{2 Jul}{1:36}. Start with a set $I$ of names for base objects. The \emph{empty structure} on $I$ is $T_0(\cC)=\cC^I$, families of objects with no further data. Then repeat the following steps, transfinitely if need be, each time using a \emph{small} set of new items.

\begin{description}
\item[(A)] Begin with the empty structure on $I$. It is represented by the envelope $\widetilde I$ of the discrete category $I$.
\item[(B)] \emph{Add axioms.} If $T$ is represented by $\cR$, choose a set $\Sigma$ of arrows of $\cR$ and require that they become isomorphisms. The new theory is represented by $\cR[\Sigma^{-1}]$.
\item[(C)] \emph{Add operations.} Choose pairs $(a_h,b_h)$ of objects of $\cR$. A structure of the new kind is a structure $\xi$ of the old kind together with arbitrary arrows $a_h(\xi)\to b_h(\xi)$. The new representing category is obtained by freely adding arrows $a_h\to b_h$ and restoring the limits and colimits.
\item[(D)] \emph{Combine.} Take small products, or 2-limits, of theories already constructed. It is represented by the 2-colimit of the representing categories.
\end{description}

The objects of $\cR$ have a concrete meaning. An object $a$ gives, for each structure $\xi$ in each $\cC$, an object $a(\xi)$ of $\cC$, compatibly with functors in $\Delta$. He calls this a \emph{construction} on structures of kind $T$. So $\cR$ is recovered as the category of all constructions \ts{20 Jun}{7:44--7:47}. For groups, $G$, $G\times G$, the set of commuting pairs $\{(x,y):xy=yx\}$ and the kernel of $x\mapsto x^n$ are constructions using finite limits. The abelianisation $G^{ab}$ is one that uses colimits.

\begin{example}[The centre is not a construction]\label{ex:centre}
The centre $Z(G)$ is offered as an example, and then the objection is made and accepted that it does not qualify \ts{20 Jun}{7:46--7:51}. The reason is clear from functoriality. A homomorphism $G\to G'$ does not map $Z(G)$ to $Z(G')$: consider the inclusion of a subgroup of order 2 in the symmetric group $S_3$. But any construction built from limits and colimits is functorial in $G$. The definition of the centre involves the quantifier ``for all $y$'', which amounts to an internal Hom, and we saw in Section~\ref{sec:topoi} that these are not preserved by inverse images.
\end{example}

\begin{example}[What is not algebraic]\label{ex:notalg}
For $\Delta$ the 2-category of topoi with inverse image functors, he gives other examples of natural notions that are not theories in his sense \ts{20 Jun}{8:18--8:20} \ts{27 Jun}{8:57--8:59}.
\begin{itemize}
\item \emph{A group acting faithfully on an object.} Faithfulness for a sheaf of groups does not imply faithfulness on stalks, so $f^*$ does not preserve it.
\item \emph{Locally constant objects.} The property is preserved by $f^*$. But for any theory represented by a topos, $T(\cE)$ is closed under filtering colimits in the category of structures, and locally constant sheaves are not. On a totally disconnected space such as $\{0\}\cup\{\frac1n\}$, every sheaf is a filtering colimit of locally constant ones.
\end{itemize}
The second case can be repaired, for objects locally isomorphic to a fixed finite set, by admitting only \emph{isomorphisms} as morphisms. The representing topos is then $BS_n$, by Section~\ref{sec:torsors} \ts{12 Jul}{3:46--3:52}.
\end{example}

\subsection{Finite products and finite limits}\label{sec:finite}

\begin{example}[Finite products]
Let $\Delta$ be the categories with finite products. The envelope of one object $X$ is the category with objects $X^n$, $n\ge0$. A map $X^n\to X^m$ in it is an $m$-tuple of projections, that is, a map of finite sets $\{1..m\}\to\{1..n\}$. So the envelope is $\Fin\op$ \ts{11 Jul}{6:32--6:33}. Adding operations and equations never adds new objects. So a theory with one base object is a category with objects $X^n$, determined by the sets $H_n=\Hom(X^n,X)$ of $n$-ary operations and their composition. He refers to Lazard's \emph{analyseurs}, introduced for a similar purpose \ts{11 Jul}{6:35}. These are Lawvere's algebraic theories. For groups, $H_n$ is the free group on $n$ letters.
\end{example}

\begin{example}[Why finite products are restrictive]
Being a group is not an equational condition on monoids, because a submonoid of a group need not be a group: take $\N\subset\Z$. A class of algebras defined by equations is closed under subalgebras \ts{11 Jul}{7:05--7:06}. But it is an axiom in the sense of step (B): a monoid $M$ is a group if and only if $M\times M\to M\times M$, $(x,y)\mapsto(x,xy)$, is an isomorphism. The passage from ``equalise two arrows'' to ``invert an arrow'' is a real extension.
\end{example}

With finite limits the theory takes a final form.

\begin{definition}
Let $\cS$ be a category with filtering colimits. An object $a$ is \emph{of finite presentation} if $\Hom(a,-)$ commutes with filtering colimits.
\end{definition}

For groups, rings or modules this is the usual notion: finitely many generators and finitely many relations.

\begin{theorem}\label{thm:gu}
Let $\cR$ be a small category with finite limits, let $T(\cC)=\Lex(\cR,\cC)$ be the theory it represents, and let $\cS=T(\Set)$. Then $r\mapsto\Hom(r,-)$ is a fully faithful functor $\cR\op\to\cS$, and
\begin{enumerate}[label=(\alph*)]
\item every object of $\cS$ is a filtering colimit of objects of $\cR\op$, so $\cS\simeq\Ind(\cR\op)$;
\item if idempotents split in $\cR$, which is automatic with finite limits, then $\cR\op$ is the category $\cS_{fp}$ of objects of finite presentation in $\cS$.
\end{enumerate}
So the theory is determined by its models in sets, namely $\cR\simeq(\cS_{fp})\op$.
\end{theorem}
\begin{proof}
$\Hom(r,-)$ is left exact, so it is in $\cS$, and Yoneda gives full faithfulness. If $M\colon\cR\to\Set$ is left exact, the category of pairs $(r,m)$ with $m\in M(r)$ has finite limits. So its opposite is filtering, and $M$ is the colimit over it of the functors $\Hom(r,-)$. Filtering colimits of left exact functors are left exact and are computed objectwise, so $\Hom_\cS(\Hom(r,-),M)=M(r)$ commutes with them, and $\Hom(r,-)$ is of finite presentation. Conversely, if $M$ is of finite presentation, write $M=\colim\Hom(r_i,-)$. The identity of $M$ factors through some $\Hom(r_i,-)$, so $M$ is a retract of it, and retracts of objects of $\cR\op$ are in $\cR\op$.
\end{proof}

\begin{example}\label{ex:grp}
The category that represents ``group'' for finite limits is the opposite of the category of finitely presented groups. The universal group is $\Z$. It is a group object in the opposite category, so in $\Grp$ it has a \emph{cogroup} structure $\Z\to\Z*\Z$, $x\mapsto x_1x_2$. A group $G$ corresponds to the left exact functor $\Hom(-,G)$, with $\Hom(\Z,G)$ the underlying set \ts{2 Jul}{0:40--0:41}. For commutative rings, $\cR$ is the opposite of finitely presented rings, that is, the category of affine schemes of finite presentation over $\Z$. The universal ring is $\Z[t]$, the affine line.
\end{example}

This is the material of \ts{11 Jul}{6:03--6:17}. It had been published in 1971 by Gabriel and Ulmer, and the resulting equivalence between small categories with finite limits and ``locally finitely presentable'' categories is called Gabriel--Ulmer duality.

\subsection{All limits: a cautionary tale}\label{sec:errors}

Take now for $\Delta$ the categories with \emph{all} small limits. On 2~July he proves that things are simpler still. On 10~July he opens by saying that some of it was false.

\paragraph{What is true.} Suppose $\cR$ has all small limits and suitable cogenerators. Then any limit-preserving functor $\cR\to\Set$ is representable, so
\[T(\Set)=\sHom_\Delta(\cR,\Set)\simeq\cR\op.\]
The representing category is the opposite of the category of models \ts{2 Jul}{0:31--0:33}. So the theory of groups, with arbitrary limits allowed, is represented by $\Grp\op$. Morphisms of theories $T\to T'$ become functors between categories of models that preserve limits and have a left adjoint. The left adjoints are the familiar free constructions: the group enveloping a monoid, the free group on a set \ts{2 Jul}{1:18--1:21} \ts{2 Jul}{1:44--1:46}.

\paragraph{First error: transitivity of generators.} He had claimed that if $\cR$ is built from a set $I$ of base objects, then every object of $\cR$ is a limit of objects of $I$. In terms of models, every group would be a colimit of copies of $\Z$, using all maps between them. The claim rested on a transitivity that fails \ts{10 Jul}{3:39--3:41}.

\begin{definition}
A full subcategory $\cC\subseteq\cS$ is \emph{strictly generating} (today: \emph{dense}) if $\cS\to\hC$, $X\mapsto\Hom(-,X)|_\cC$, is fully faithful. Equivalently, each $X$ is the colimit of the objects of $\cC$ over it.
\end{definition}

\begin{example}\label{ex:Z}
In $\Grp$ take $\cC=\{\Z\}$. Here $\hC$ is the category of sets with an action of the multiplicative monoid $(\Z,\cdot)$. A group $G$ goes to its underlying set with the power maps $x\mapsto x^n$. This is faithful but not full: a map with $f(x^n)=f(x)^n$ need not be a homomorphism. So $\Z$ is not strictly generating. A group is not determined by its power maps. The subcategory $\{\Z,\Z*\Z\}$ is strictly generating, because $\Z*\Z$ carries the multiplication. The lesson is that one must first pass to finite products of base objects, or in models, to finite sums.
\end{example}

There was a mistake in SGA~4 behind this, and he returns to it on 12~July \ts{12 Jul}{0:36--0:58}. Consider the condition: (c) for every $X$ there is \emph{some} strictly epimorphic family $(Y_i\to X)$ with $Y_i\in\cC$. Strictly epimorphic means that $X$ is the quotient of the $Y_i$ by the relations given by the fibre products $Y_i\times_XY_j$. It had been stated as equivalent to $\cC$ being strictly generating. But the full family of maps to $X$ may fail to be strictly epimorphic when a smaller one is. The two inclusions $\Z\rightrightarrows\Z*\Z$ form a strictly epimorphic family, and the family of \emph{all} maps $\Z\to\Z*\Z$ does not. He gives the correct statement: the implication holds if the family is strictly epimorphic and remains epimorphic after base change. In a topos every epimorphic family has these properties, and that is why, being used to topoi, he had not noticed.

\paragraph{Second error: smallness.} He had claimed that a category $\cS$ with colimits and a small strictly generating subcategory is the category of models of a theory. His own counterexample is $\cS=\Set\op$, for which $\{0,1\}$ is a generator \ts{10 Jul}{3:43}. There follows the liveliest exchange of the course. Someone objects that $\Set\op$ \emph{is} algebraic: $E\mapsto P(E)$ is an equivalence of $\Set\op$ with the category of \emph{complete atomic Boolean algebras}. Both sides are right, and the resolution is in the word ``small''.

A complete Boolean algebra has operations $\bigvee_I$ for index sets $I$ of \emph{every} size. The operations, and the distributive laws relating them, form a class and not a set. Step (C) of his definition allows only a small set of new arrows at each stage, so this theory is not admitted \ts{10 Jul}{3:52--4:07}. Someone in the room describes it as second order. Another way to see that $\Set\op$ is different: a structure given by a small set of operations has a bound on their arity, and that forces a certain compatibility with sufficiently filtering colimits, which $\Set\op$ does not have.

\subsection{Accessible categories}

To express this compatibility he recalls a theory he had developed for SGA~4, Exposé~I, §9. Let $\pi$ be an infinite cardinal. An ordered set is \emph{$\pi$-dominating} if every family of at most $\pi$ elements has an upper bound.\footnote{In current terminology it is $\pi^+$-directed. He settles on ``dominating'' during the session \ts{10 Jul}{4:14}.}

\begin{definition}
Suppose that $\cS$ has colimits over $\pi$-dominating ordered sets. An object $a$ is \emph{$\pi$-accessible} if $\Hom(a,-)$ commutes with these colimits. $\cS$ is \emph{accessible} if for some $\pi$ it has a small strictly generating subcategory consisting of $\pi$-accessible objects.
\end{definition}

\begin{theorem}[\ts{10 Jul}{4:49--5:27}]\label{thm:acc}
Let $\cS$ have all small colimits. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item $\cS$ is accessible.
\item $\cS\simeq\Ind_\pi(\cC)$ for some $\pi$ and some small $\cC$, where $\Ind_\pi(\cC)$ is obtained from $\cC$ by freely adding colimits over $\pi$-dominating sets.
\item For some $\pi$, the $\pi$-accessible objects of $\cS$ form an essentially small, strictly generating subcategory.
\end{enumerate}
In that case every object of $\cS$ is $\pi$-accessible for some $\pi$, and $\cS$ is the union of an increasing chain of small subcategories $\cS_\pi$, indexed by cardinals.
\end{theorem}

The case $\pi$-dominating replaced by filtering is Theorem~\ref{thm:gu}. In a phrase he likes, the whole category can be reconstructed from a small one. And the correct theorem on models is this: \emph{the categories of models of algebraic theories defined by limits are the accessible categories with small colimits}. Functors between them are treated in the same spirit: a functor $\cS\to\cS'$ between such categories has a left adjoint if and only if it commutes with limits and is accessible, that is, commutes with $\pi$-dominating colimits for large $\pi$ \ts{2 Jul}{1:20}.

\begin{proposition}[\ts{10 Jul}{4:40--4:45}]
$\Set\op$ is not accessible.
\end{proposition}
\begin{proof}
We show that if $X$ is accessible as an object of $\Set\op$, then $X$ has at most one element. Since these sets do not generate $\Set\op$, that is enough. Suppose that $X$ has two distinct elements $x,x'$, and is $\pi$-accessible in $\Set\op$. Let $I$ be a set of cardinality greater than $\pi$, and for $I'\subseteq I$ let $Y_{I'}=\{0,1\}^{I'}$. Then $Y_I$ is the limit of the $Y_{I'}$ over the subsets $I'$ with at most $\pi$ elements, and these form a $\pi$-dominating ordered set. So every map $Y_I\to X$ would factor through some $Y_{I'}$. But the map sending one chosen point of $Y_I$ to $x$ and all other points to $x'$ does not factor through any projection $Y_I\to Y_{I'}$ with $I'\ne I$.
\end{proof}

He asks whether a category and its opposite can both be accessible, and suggests that this forces the category to be trivial \ts{10 Jul}{4:48}. The answer had just been published. If $\cS$ and $\cS\op$ are both accessible with colimits, then $\cS$ is a preordered set, equivalent to a complete lattice. So the guess is right except that a complete lattice need not be a point.

\begin{remark}
On a tape labelled 2~July he sketches a theorem that the 2-limit of a small diagram of accessible categories and accessible functors is accessible \ts{2 Jul}{1:22--1:35}. He regrets that the proof in SGA~4 takes twenty pages and hopes someone will clean it up. This was done by Makkai and Paré, whose book of 1989 made accessible categories a subject of their own. They drop the assumption that colimits exist. The accessible categories with colimits, which are his main concern here, are now called \emph{locally presentable}.
\end{remark}

\subsection{Taking stock}

For a general type $\Delta$ his main questions remain open at the end of the seminar, and he says so \ts{27 Jun}{9:57} \ts{2 Jul}{2:07}. When does an object $\cR$ with a functor $I\to\cR$ come from a stepwise construction? Is it enough that $\cR$ has no proper subobject in $\Delta$ containing $I$? For three types he has complete answers.

\begin{center}\small
\begin{tabular}{@{}p{0.2\textwidth}p{0.36\textwidth}p{0.34\textwidth}@{}}
\toprule
\textbf{Type $\Delta$}&\textbf{Representing categories}&\textbf{Models in $\Set$}\\\midrule
finite limits&small categories with finite limits&$\Ind(\cR\op)$; locally finitely presentable categories\\
all limits&opposites of accessible categories with colimits&$\cR\op$\\
topoi&all topoi&fibre functors on $\cR$\\
\bottomrule
\end{tabular}
\end{center}

The last line is the subject of the next section. Notice the difference in the last column. In the first two cases the theory is determined by its models in sets. In the third it is not.
\newpage
\section{Classifying topoi}\label{sec:classifying}
\begin{guide}
\textbf{12 July}, with its preparation at the end of 11~July. The session lasts more than five hours and is the summit of the course. The main sequence is: finite-limit theories \ts{12 Jul}{0:00--0:10}; subtopoi as axioms \ts{12 Jul}{0:12--0:26}; the theorem \ts{12 Jul}{1:03--2:31}, which is technical and can be skipped on a first hearing; one object without structure \ts{12 Jul}{2:31--3:01}; torsors \ts{12 Jul}{3:10--3:36}; vector bundles and coverings \ts{12 Jul}{3:37--3:52}; fields and flat modules \ts{12 Jul}{4:39--4:53}. The recording has more gaps here than anywhere else.
\end{guide}

\subsection{The definition}

Let $T$ be a kind of structure that makes sense in topoi and is preserved by inverse images. So for a morphism $f\colon\cE\to\cF$ there is a functor $f^*\colon T(\cF)\to T(\cE)$.

\begin{definition}
A \emph{classifying topos} for $T$ is a topos $\cS[T]$ (he writes $B_T$) with a structure $U\in T(\cS[T])$ such that, for every topos $\cE$, the functor $f\mapsto f^*U$ is an equivalence between the category of morphisms $\cE\to\cS[T]$, with transformations $f^*\to g^*$ as arrows, and $T(\cE)$.
\end{definition}

So a structure of kind $T$ on a space $X$ is the same thing as a map from $X$ to the space $\cS[T]$. Every such structure is the pullback of one universal example. This is the pattern of classifying spaces in topology, where $n$-dimensional vector bundles on $X$ correspond to homotopy classes of maps to a Grassmannian. Here there are no homotopy classes: maps correspond to structures, and transformations of maps to homomorphisms.

Taking $\cE=\Set$, the points of $\cS[T]$ are the ordinary models of $T$ in sets. For example the classifying topos of groups is a space whose \emph{points are the groups}, and whose maps between points are homomorphisms.

\subsection{Theories with finite limits}

\begin{theorem}\label{thm:finlimtopos}
Let $\cR$ be a small category with finite limits. Then $\widehat\cR$ is a classifying topos for the theory $T(\cE)=\Lex(\cR,\cE)$.
\end{theorem}
\begin{proof}
This is Theorem~\ref{thm:mapsite} for the trivial topology.
\end{proof}

By Theorem~\ref{thm:gu}, $\cR\op$ is the category of finitely presented models. So for a theory with finite limits
\[\cS[T]=\text{all functors }\{\text{finitely presented models of }T\}\longrightarrow\Set.\]

\begin{example}\label{ex:cltop}
\begin{enumerate}[label=(\alph*)]
\item The classifying topos of \textbf{groups} is the category of functors from finitely presented groups to sets. The universal group is the forgetful functor, represented by $\Z$ \ts{12 Jul}{0:02}.
\item The classifying topos of \textbf{commutative rings} is the category of functors from finitely presented rings to sets, or presheaves on affine schemes of finite type over $\Z$. The universal ring is the forgetful functor, the affine line. Schemes themselves are among the objects of this topos, through their functors of points \ts{12 Jul}{0:03--0:04}.
\item The classifying topos of \textbf{objects}, with no structure at all, is the category of functors from finite sets to sets. We study it below.
\end{enumerate}
\end{example}

These are huge categories, but as spaces they are quite simple. If $T$ has finite limits, the category $\cR$ has a final object, so $\Gamma$ is evaluation at an object and is exact. All cohomology of $\cS[T]$ vanishes in positive degrees, as he remarks \ts{12 Jul}{4:18}. Interesting topology begins when axioms are added.

\subsection{Axioms are subtopoi}\label{sec:subtopoi}

\begin{definition}
A morphism $i\colon\cE'\to\cE$ is an \emph{embedding}, and $\cE'$ a \emph{subtopos} of $\cE$, if $i_*$ is fully faithful.
\end{definition}

For sober spaces, the subspaces of $X$ give subtopoi of $\Sh(X)$, but there are more subtopoi than subspaces \ts{12 Jul}{0:18}. For example, the smallest dense subtopos of $\Sh(\R)$ is contained in both $\Sh(\mathbb Q)$ and $\Sh(\R\setminus\mathbb Q)$. It is not empty, and it has no points.

\begin{theorem}\label{thm:subtopoi}
Let $\cE=\Sh(\cC,J)$. The following correspond to one another bijectively.
\begin{enumerate}[label=(\alph*)]
\item Subtopoi of $\cE$, up to equivalence.
\item Topologies on $\cC$ finer than $J$.
\item Classes $\Sigma$ of arrows of $\cE$ that are the arrows inverted by some left exact, cocontinuous functor from $\cE$ to a topos.
\end{enumerate}
\end{theorem}

From (a) to (c), take the arrows inverted by $i^*$. From (c) to (a), take the objects $X$ for which $\Hom(u,X)$ is bijective for all $u\in\Sigma$. This is stated at \ts{12 Jul}{0:12--0:25}, with a reference to exercises in SGA~4. Now recall that an axiom, in his sense, is the requirement that a certain arrow between constructions become an isomorphism, and that when $T$ is represented by a topos $\cE$ the constructions are the objects of $\cE$. So he can read off his conclusion.

\begin{corollary}
Let $T$ be classified by $\cE$. The theories obtained from $T$ by adding axioms are classified by the subtopoi of $\cE$. If $\cE=\Sh(\cC,J)$, they correspond to the topologies finer than $J$.
\end{corollary}

Problem two is therefore solved, and he calls the solution the simplest one could imagine \ts{12 Jul}{0:23}. The set of axioms may look large, but it can always be replaced by a small one. It is enough to say that the new covering families of $\cC$, of which there is only a set, become epimorphic \ts{12 Jul}{1:19--1:22}.

\subsection{The theorem}

\begin{theorem}[\ts{12 Jul}{1:03--2:31}]\label{thm:main}
Take for $\Delta$ the 2-category of topoi, with inverse image functors as morphisms.
\begin{enumerate}[label=(\alph*)]
\item A theory is algebraic, in the sense of Section~\ref{sec:algebraic}, if and only if it is represented by a topos. In particular every topos is the classifying topos of some algebraic theory.
\item A family $B\colon I\to\cR$ of objects of a topos $\cR$ can serve as the base objects of such a description if and only if the finite products of objects $B(i)$ generate $\cR$.
\end{enumerate}
\end{theorem}
\begin{proof}[Sketch of proof]
\emph{Algebraic theories are represented by topoi.} The empty structure on $I$ has finite limits, so Theorem~\ref{thm:finlimtopos} applies. Adding axioms gives a subtopos. Adding arrows $a_h\to b_h$ and combining theories are both cases of a 2-colimit of representing categories, so they reduce to the existence of limits in the 2-category of topoi. For that, choose compatible small generating subcategories $\cC_i\subseteq\cR_i$ closed under finite limits. Let $\cC$ be the 2-colimit of the $\cC_i$ as categories, and form the topos of presheaves on the category obtained from $\cC$ by adding finite limits. The required structures are functors from $\cC$ satisfying a small set of axioms: the restriction to each $\cC_i$ is left exact and respects coverings. So the theory is represented by a subtopos.

\emph{Every topos represents an algebraic theory.} Let $\cR$ be a topos and $\cC\subseteq\cR$ a small generating subcategory closed under finite limits. Then $\cR=\Sh(\cC,J)$. By Theorem~\ref{thm:mapsite} the theory represented by $\cR$ is: a left exact functor on $\cC$ sending coverings to epimorphic families. To be a functor on $\cC$ is a structure with one base object for each object of $\cC$, one operation for each arrow, and axioms for composition. Left exactness and the covering condition are axioms. All these form small sets.

Part (b) is proved by following the generators through the steps of the construction, and conversely by carrying out the construction with $I$ as base: first add all arrows of $\cR$ between finite products of the $B(i)$, then impose the axioms.
\end{proof}

So an algebraic theory with values in topoi \emph{is} a topos. Algebra, in this sense, has become a chapter of geometry, or of ``general topology'' in the sense of the first sentence of the course. In geometric terms, adding axioms is passing to a subspace, adding data is passing to a space fibred over the first, and combining two independent structures is taking a product.

He is struck by how easily the existence of limits of topoi comes out. SGA~4 had made heavy weather of it. He attributes that to an earlier fear of canonical isomorphisms \ts{12 Jul}{1:23--1:36} \ts{12 Jul}{4:11}.

\subsection{The space of all sets}\label{sec:object}

The simplest theory has one base object, no operations and no axioms. A model in $\cE$ is an object of $\cE$. By Theorem~\ref{thm:finlimtopos} its classifying topos is
\[\cS[\mathbb O]=\sHom(\Fin,\Set),\]
with universal object the inclusion $U\colon\Fin\to\Set$. Its points are all sets, and a morphism $\cE\to\cS[\mathbb O]$ is the same as a sheaf on $\cE$. So this topos is to sheaves what the real line is to continuous functions.

\begin{remark}
He describes the objects of this topos as augmented simplicial sets \ts{12 Jul}{2:35}. They are similar but not the same. Simplicial sets are \emph{contravariant} functors on \emph{ordered} finite sets. Here the functors are covariant, and finite sets carry no order.
\end{remark}

What axioms can be imposed on an object $X$, with nothing else given? By Section~\ref{sec:subtopoi} this asks for the subtopoi of $\cS[\mathbb O]$. He writes a diagram of them on the board, describing each by the finite sets $\{1,\dots,n\}$ that it contains as points \ts{12 Jul}{2:41--2:59}. As far as the transcription shows, the diagram has six entries.

\begin{center}
\begin{tikzcd}[row sep=1.6em,column sep=2.2em]
& \N:\ \text{no axiom} & \\
\N^*:\ X\to e\text{ epi}\arrow[ur,hook] & & \{0,1\}:\ X\to e\text{ mono}\arrow[ul,hook]\\
& \{1\}:\ X\cong e\arrow[ul,hook]\arrow[ur,hook] & \{0\}:\ X\cong\emptyset\arrow[u,hook]\\
& \varnothing:\ \emptyset\cong e\arrow[u,hook]\arrow[ur,hook] &
\end{tikzcd}
\end{center}

The entry $\{0,1\}$ is a familiar space. An object $X$ with $X\to e$ a monomorphism is a subobject of $e$, or an open subset when $\cE$ is a space. So this subtopos classifies open sets. It is $\Sh(S)$, with $S$ the \emph{Sierpiński space}: two points, one open and one closed. It is the spectrum of a discrete valuation ring. He points out that every sober space embeds in a product of copies of it, so that for general spaces it plays the part that the interval plays for compact Hausdorff ones \ts{12 Jul}{2:55--2:59}.

\begin{caution}[Correction: there are infinitely many]
A little later he says that for \emph{two} objects one should ``here again'' expect only finitely many subtopoi \ts{12 Jul}{3:01}. For one object there are already infinitely many, since one can impose the axiom that $X$ has \emph{at most $n$ elements}:
\[\text{for all }x_0,\dots,x_n\in X,\ \text{ some two of them are equal.}\]
In his language: the map $\coprod_{i<j}\{x_i=x_j\}\to X^{n+1}$ is an epimorphism. The diagram above contains only the case $n=1$, and $n=0$ in the form $X\cong\emptyset$. The full answer is in the next theorem. I may be misreading a board that I cannot see, but nothing in the transcription suggests the missing cases.
\end{caution}

\begin{theorem}\label{thm:subobj}
The subtopoi of $\cS[\mathbb O]$ correspond bijectively to the following sets of natural numbers, the sizes of the finite sets that satisfy the axioms:
\[\varnothing,\quad\{0\},\quad\{1,\dots,n\},\quad\{0,1,\dots,n\}\ \ (n\ge1),\quad\N^*,\quad\N.\]
\end{theorem}
\begin{proof}
\emph{Every subtopos has enough points.} $\cS[\mathbb O]$ is presheaves on $\cC=\Fin\op$. A sieve on the object $n$ of $\cC$ is a set $R$ of maps $n\to m$ of finite sets, closed under composition with maps out of $m$. Suppose $n\ge1$. A map $u\colon n\to m$ factors as a surjection $n\to k$ followed by an injection $k\to m$ with $k\ge1$. The injection has a left inverse, so $u\in R$ if and only if the surjection is in $R$. As there are finitely many surjections out of $n$, the sieve $R$ is finitely generated. For $n=0$, any two maps $0\to m$, $0\to m'$ with $m,m'\ge1$ factor through each other, so the same holds. So every topology on $\cC$ is generated by finite covering families. As $\cC$ has finite limits, the topos of sheaves is coherent, and a theorem of Deligne (SGA~4, Exposé~VI) says that it has enough points.

\emph{So a subtopos is determined by its points,} which form a class $\mathcal M$ of sets, closed under filtering colimits and in particular under retracts. If $n\in\mathcal M$ and $1\le m\le n$, then $m\in\mathcal M$, since $m$ is a retract of $n$. If $\mathcal M$ contains an infinite set, it contains all non-empty finite sets, for the same reason. If it contains arbitrarily large finite sets, it contains all non-empty finite sets, hence all infinite sets, each being the filtering union of its finite non-empty subsets. So $\mathcal M$ is determined by the numbers in it, and only the listed sets are possible.

\emph{All of them occur}, by combining the axioms ``at most $n$ elements'' and ``$X\to e$ is an epimorphism'', together with $X\cong\emptyset$ and $\emptyset\cong e$.
\end{proof}

This confirms his assertion that in this case a subtopos is known from the finite points it contains \ts{12 Jul}{2:40}. He recommends the analogous problems, for two objects, for an arrow $X\to Y$, for an object with an endomorphism, and for a composition law, as the best way to get acquainted with topoi \ts{12 Jul}{3:01--3:03}.

\begin{exercise}
Find the subtopoi of the classifying topos of \emph{subobjects of $e$}, that is, of $\Sh(S)$. Compare with the list above.
\end{exercise}

\subsection{Torsors, and why \texorpdfstring{$BG$}{BG} is called classifying}\label{sec:torsors}

What does the topos $BG$ of $G$-sets classify? On 25~May he had postponed the question for want of the word ``morphism''. The answer comes on 12~July \ts{12 Jul}{3:10--3:15}. Here $G$ acts on the right on $P$ and on the left on sets $S$, and $P\times^GS$ is the quotient of $P\times S$ by $(pg,s)\sim(p,gs)$.

\begin{theorem}\label{thm:BG}
Let $G$ be a group and $\cE$ a topos. Associating to a morphism $f\colon\cE\to BG$ the object $f^*(G)$, with $G$ acting on itself, is an equivalence between $\Homtop(\cE,BG)$ and the category of $G$-torsors in $\cE$. The inverse image attached to a torsor $P$ is $S\mapsto P\times^GS$.
\end{theorem}
\begin{proof}
A functor $BG\to\cE$ that commutes with colimits is the same as an object $P$ of $\cE$ with a right action of $G$, since $BG$ is a presheaf category on a category with one object. It is given by $\Phi(S)=P\times^GS$, and $P=\Phi(G)$. We must show that $\Phi$ is left exact if and only if $P$ is a torsor.

Suppose $\Phi$ is left exact. The final $G$-set goes to the final object, so $P/G\cong e$, and $P\to e$ is an epimorphism. Let $G$ act on $G\times G$ diagonally. As a $G$-set this is a sum of copies of $G$ indexed by the elements $k=g^{-1}g'$. So $\Phi(G\times G)\cong\coprod_{k\in G}P=P\times G$, and the canonical map to $\Phi(G)\times\Phi(G)=P\times P$ is $(p,k)\mapsto(p,pk)$. It is an isomorphism by assumption. So $P$ is a torsor.

Conversely let $P$ be a torsor. Left exactness can be checked after the base change along the epimorphism $P\to e$, because base change along an epimorphism is conservative and commutes with everything in sight. After this base change $P$ has a section, so $P\cong G$ and $\Phi(S)\cong S$, viewed as a constant object. The functor sending a set to the constant object is left exact.
\end{proof}

So a morphism from a space $X$ to $BG$ is exactly a principal covering of $X$ with group $G$. Compare the classical statement that homotopy classes of maps from $X$ to the classifying space correspond to \emph{isomorphism classes} of such coverings. In particular $H^1(X,G)$ is the set of isomorphism classes of morphisms $X\to BG$.

Notice what has happened to the condition ``torsor''. It is a rather subtle condition, partly a limit and partly a colimit. The topos that classifies it is just the category of $G$-sets, with no conditions at all. A member of the audience remarks how striking this is \ts{12 Jul}{3:36}.

\paragraph{The relative case.} Let $G$ be a group object in a topos $\cS$. The topos $BG$ of objects of $\cS$ with $G$-action lies over $\cS$, and a morphism $\cE\to BG$ over $\cS$ is a torsor in $\cE$ under the inverse image of $G$ \ts{12 Jul}{3:16--3:36}. The universal torsor is $G$ itself acting on the left by translations, which makes it an object of $BG$, and on the right by translations, which makes it a torsor. The two commute.

\begin{example}[Vector bundles]\label{ex:vb}
Take for $\cS$ the classifying topos of commutative rings, with universal ring $A$, and $G=\GL_n(A)$. A morphism $\cE\to B\GL_n(A)$ consists of a ring $\cO$ in $\cE$ and a $\GL_n(\cO)$-torsor, which is equivalent to an $\cO$-module locally isomorphic to $\cO^n$. So there is a universal vector bundle of rank $n$ \ts{12 Jul}{3:37--3:44}. He explains the use of this. Constructions such as Chern classes can be made once, in the universal case, where the topos is completely explicit, and then pulled back. One caution, which he adds a little later: the equivalence only sees \emph{isomorphisms} of bundles, not all linear maps.
\end{example}

\begin{example}[Finite coverings]
Objects of $\cE$ locally isomorphic to a set with $n$ elements, with isomorphisms as arrows, are $S_n$-torsors in disguise. So they are classified by $BS_n$ \ts{12 Jul}{3:49--3:52}. This is the repair announced in Example~\ref{ex:notalg}.
\end{example}

The principle behind both examples: \emph{objects locally isomorphic to a given object $M$ correspond to torsors under $\Aut(M)$}. To an object $N$ one associates the sheaf of isomorphisms from $M$ to $N$, and to a torsor $P$ the twisted object $P\times^{\Aut(M)}M$. It holds for any kind of object that can be glued, that is, in any stack \ts{12 Jul}{3:39--3:41}.

\subsection{Rings, and the topologies of algebraic geometry}\label{sec:rings}

Let $\cC$ be the category of affine schemes of finite type over $\Z$. The topos $\hC$ classifies rings, and finer topologies classify rings with axioms. The topologies used by algebraic geometers were invented for geometric reasons. It turns out that each of them \emph{is} a natural axiom on rings.

\begin{center}\small
\begin{tabular}{@{}p{0.4\textwidth}p{0.5\textwidth}@{}}
\toprule
\textbf{Topology on affine schemes}&\textbf{Rings $A$ classified}\\\midrule
trivial&all commutative rings\\
Zariski&local rings\\
étale&strictly henselian local rings\\
constructible: $Y$ closed and its complement cover&fields (Example~\ref{ex:field})\\
\bottomrule
\end{tabular}
\end{center}

\begin{example}[Zariski]
The Zariski coverings are generated by families $\Spec B_{b_i}\to\Spec B$ with $\sum b_i=1$, including the empty covering of $\Spec 0$. By pulling back it is enough to treat two elements $b$, $1-b$ of the universal such ring $\Z[t]$, and the empty family. So the condition on a ring $A$ in $\cE$ is
\[A^*\ \sqcup\ (1-A^*)\longrightarrow A\ \text{ is an epimorphism, and } 0\neq1\text{ in the sense of Example~\ref{ex:field}}.\]
Locally, for each $a$, either $a$ or $1-a$ is invertible. In $\Set$ this says that $A$ is a local ring. So a \emph{locally ringed topos} is a topos with a morphism to the Zariski topos \ts{12 Jul}{3:44}. 
\end{example}

\begin{example}[Fields]
Let a covering of $\Spec B$ be given by a closed subscheme $\Spec B/b$ and its open complement $\Spec B_b$. For $B=\Z[t]$ and $b=t$ this is $\{0\}\sqcup\mathbb G_m\to\mathbb A^1$, and the axiom is that $e\sqcup A^*\to A$ is an epimorphism. It is automatically a monomorphism when $0\ne1$. So we get the fields of Example~\ref{ex:field}. Nilpotent elements must become zero, so one may use reduced schemes. He describes the topos in detail, starting from the constructible topology on a scheme \ts{12 Jul}{4:39--4:46}.
\end{example}

\begin{example}[Flat modules]
Asked for more examples, he works out flatness on the spot \ts{12 Jul}{4:46--4:53}. A module $M$ over a commutative ring $A$ is flat if $J\otimes M\to M$ is injective for every finitely generated ideal $J$. For fixed $n$, an ideal with $n$ generators is given by a map to $A^n$. So there is a universal case, over the object $A^n$, and flatness for ideals with $n$ generators is \emph{one} axiom. The conjunction for all $n$ is a countable set of axioms. The method is general: \emph{find the universal instance and state the condition there}.
\end{example}

He mentions having worked out dozens of such examples: reduced rings, normal rings, rings with connected spectrum, algebraically closed fields \ts{18 May}{6:12--6:14} \ts{12 Jul}{4:46}.

\subsection{Theories without models}\label{sec:nomodels}

A theory with finite limits is determined by its models in sets (Theorem~\ref{thm:gu}). A theory represented by a topos is not, since the topos may have too few points, or none. By Theorem~\ref{thm:main} the topos of measurable sets modulo null sets is the classifying topos of a theory. This theory is consistent, but it has no model in sets. He calls such theories ghosts \ts{12 Jul}{4:36}.

\begin{example}
Here is a theory without models that is easier to state. Consider a set-valued ``surjection of $\N$ onto $\R$'': for each $n\in\N$ and $r\in\R$ a subobject $U_{n,r}$ of $e$ (``$n$ goes to $r$''), such that $U_{n,r}\cap U_{n,s}=\emptyset$ for $r\neq s$, $\bigcup_rU_{n,r}=e$ for every $n$, and $\bigcup_nU_{n,r}=e$ for every $r$. There is no model in $\Set$. But the classifying topos is not empty. It is a subtopos of a space of functions $\N\to\R$, obtained by declaring each open set $\{f:r\in f(\N)\}$ to be everything. These open sets are dense, and any number of dense open sets still leaves a non-trivial subtopos behind. In logic this is the forcing that collapses a cardinal.
\end{example}

When does a theory have enough models? Deligne's theorem gives a sufficient condition: if the theory can be written with \emph{finite} covering families, its topos is coherent and has enough points. As was noticed soon afterwards, this is equivalent to Gödel's completeness theorem for a certain fragment of first-order logic. That connection is not made in the lectures, but it is the direction the subject took. A theory in Grothendieck's sense is what logicians call a \emph{geometric theory}, and Makkai and Reyes proved in detail that classifying topoi and geometric theories correspond.

\subsection{The last hour}

After the mathematics the conversation turns to foundations. The axiom of universes is much stronger than ordinary set theory, and he wonders whether the \emph{galaxies} (the transcription credits Samuel), which are closed under fewer operations and known to exist, would suffice \ts{12 Jul}{5:14--5:24}. This leads to a joke. The Weil conjectures, he says, have been proved, assuming universes. He has just received a letter saying that Deligne has given a complete proof \ts{12 Jul}{5:28}. The proof appeared the following year. But there is a serious point: categories and universes organise a hard core of precise mathematics, and make it intelligible \ts{12 Jul}{5:29--5:31}.
\newpage
\section{Reader's guide}\label{sec:guide}

\subsection{Session by session}
\begin{small}
\begin{longtable}{@{}p{0.09\textwidth}p{0.10\textwidth}p{0.55\textwidth}p{0.13\textwidth}@{}}
\toprule
\textbf{Date}&\textbf{Clock}&\textbf{Contents}&\textbf{Here}\\\midrule\endhead
4 Apr&0:00--2:33&Presheaves, sheaves, examples. Étale spaces. Limits and colimits. The associated sheaf (stated). Exactness properties.&\ref{sec:start}, \ref{sec:sheaves}\\
11 May&2:33--5:36&Torsors. Generators and injectives. Direct and inverse images. Stalks, and the main theorems on sheaves. Algebraic structures with finite limits and with colimits.&\ref{sec:sheaves}\\
18 May&5:37--8:23&Localisation. Fields and domains. Internal Hom and power object. Infinite products. Topology read from $\Sh(X)$. Stacks. Sober spaces.&\ref{sec:sheaves}, \ref{sec:topoi}\\
25 May&8:23--11:06&Continuous maps as functors. \emph{Definition of topos.} Giraud's axioms. $\Sh(X,G)$, $BG$, $\hC$. Lawvere--Tierney. Morphisms; the 2-category of topoi.&\ref{sec:def}--\ref{sec:morphisms}\\
30 May&0:01--1:55&Points as pro-objects. Functoriality in $(X,G)$ and in $\cC$. Final and empty topos. Sums. Induced topos.&\ref{sec:spec}, \ref{sec:morphisms}--\ref{sec:shriek}\\
4 Jun&1:55--4:22&Questions. Points of $\hC$, and when $\hC$ is a space. $BH\to BG$ and Galois theory. The functors $f_!$ and $f^!$. The idea of a site.&\ref{sec:presheaftopoi}--\ref{sec:local}, \ref{sec:sites}\\
6 Jun&4:22--5:12&Pretopologies and sieves. Sheaves on a site. The functor $L$ and the associated sheaf.&\ref{sec:sites}\\
20 Jun&5:12--8:27&The programme. Types of category; 2-limits. Exactness properties. Two universal problems. Representable theories, constructions, base objects. Steps A--C.&\ref{sec:programme}--\ref{sec:algebraic}\\
27 Jun&8:27--10:14&Discussion of the definition. Step D. When is a representable theory algebraic? Additive categories.&\ref{sec:algebraic}\\
2 Jul&0:00--3:32&Theories defined by all limits. Accessible functors and adjoints. Inverse limits of accessible categories. Recapitulation; change of $\Delta$.\newline {\itshape The tapes seem to be out of order. See the note below.}&\ref{sec:errors}\\
10 Jul&3:32--5:41&Retractions. Complete atomic Boolean algebras. Accessible categories, $\Ind_\pi$, cardinal filtrations.&\ref{sec:errors}\\
11 Jul&5:41--7:36&Strict generators. Finite limits and finite presentation. Finite products, analyseurs, triples. Morphisms of topoi through sites.&\ref{sec:finite}, \ref{sec:mapsite}\\
12 Jul&0:00--5:35&Classifying topoi. Subtopoi. The theorem. One object. Torsors. Vector bundles, rings, fields, flatness. Elementary topoi. Universes.&\ref{sec:classifying}\\
\bottomrule
\end{longtable}
\end{small}

\begin{caution}[A note on the order of the tapes of 2 July]
The three tapes labelled 2~July do not follow one another. Side~B of Tape~3 ends in the middle of a proof about products in a category of fractions, and Tape~1 opens in the middle of the same proof. Tape~2 uses the vocabulary of accessible categories, which is introduced on 10~July. It opens on the condition that $F$ map $E_\pi$ into $E'_\pi$, which is what is being proved when the last side of 10~July runs out, and it breaks off on a question that the first words of 11~July seem to answer. So I suggest this order: Tape~3, Tape~1, 10~July, Tape~2 of ``2~July'', 11~July. This is an inference from the text, and the recordings could settle it. If it is right, the remarks in Section~\ref{sec:errors} and the one on limits of accessible categories that carry timestamps from 0:48 to 1:54 on 2~July were made after the retractions of 10~July, not before.
\end{caution}

\subsection{Three routes}
\begin{description}
\item[A first acquaintance (about three hours).] The last twenty minutes of 18~May, then all of 25~May. Read Sections \ref{sec:sober} to \ref{sec:morphisms} beside it.
\item[Topoi as geometry (about ten hours).] 18~May to 6~June in order. Skip the questions that open 4~June, up to 2:28.
\item[Topoi as theories.] Section~\ref{sec:finite}, then 11~July from 7:10, then 12~July with Section~\ref{sec:classifying}, leaving out 1:03 to 2:31 the first time.
\end{description}

\subsection{Where this commentary departs from the lectures}

He retracts several things himself, and those are described in Section~\ref{sec:errors}. The following points are not corrected in the parts of the recordings that I have read closely. In each case the reason is given in the section indicated, so you can judge for yourself.

\begin{enumerate}
\item \emph{Dense image and faithful $f^*$} \ts{18 May}{7:47}. Density is equivalent to $f_*\emptyset=\emptyset$, and is weaker than faithfulness of $f^*$. See Section~\ref{sec:readoff}.
\item \emph{$f^!$ for sheaves of sets} \ts{4 Jun}{4:05}. It exists for many morphisms that are not isomorphisms. He expresses doubt. See Section~\ref{sec:shriek}.
\item \emph{$BG'\to BG$ for a non-injective homomorphism} \ts{4 Jun}{3:39}. It is not a localisation morphism. He says he has not checked it. See Section~\ref{sec:local}.
\item \emph{Subtopoi of the classifying topos of an object} \ts{12 Jul}{2:41--3:01}. There are infinitely many. See Theorem~\ref{thm:subobj}.
\item \emph{Augmented simplicial sets} \ts{12 Jul}{2:35}. The objects are covariant functors on unordered finite sets. See Section~\ref{sec:object}.
\end{enumerate}

One statement he leaves as a guess I have not been able to confirm or refute: that a locally connected topos in which products of epimorphisms are epimorphisms must be a presheaf topos (Section~\ref{sec:presheaftopoi}). If you know a reference or a counterexample, it would be worth adding.

\subsection{How far to trust the transcription, and this text}

The transcription is a draft. It began as a machine transcription, was then corrected, and marks its doubts with \textsf{[?]} and \textsf{[inaudible]}. About four fifths of the passages marked inaudible are in the four sessions of July. Formulas written on the board are often missing, and the direction of arrows is a frequent source of confusion, for the transcribers and sometimes for the speaker.

For this commentary I read the sessions of 18~May, 25~May, 30~May, 4~June and 6~June in full, and 12~July in full up to about 3:51. For 4~April, 11~May, 20~June, 27~June, 2~July, 10~July and 11~July, and for the rest of 12~July, I read the beginning of every timed paragraph and then selected passages in full. So statements here about what he does \emph{not} say in those sessions should be treated with caution. I worked from the text alone, and I have not listened to the recordings. The timestamps are taken from the transcription. References to the literature are from general knowledge. Check them before you rely on them.

\subsection{What happened next}

\begin{itemize}
\item \textbf{Logic.} Geometric theories and classifying topoi were developed by Joyal, Makkai, Reyes and others in the 1970s. Caramello's work since 2010 uses different sites of one classifying topos to transfer results between theories. Theorem~\ref{thm:subtopoi} is a basic tool there.
\item \textbf{Every topos is a quotient of a space.} Joyal and Tierney (1984) proved that every topos is equivalent to equivariant sheaves for a groupoid in the category of \emph{locales}, spaces described by their open sets without points. So $\Sh(X,G)$ is not far from the general case.
\item \textbf{Infinite products again.} His question about products of epimorphisms in Section~\ref{sec:yoga} reappeared in the pro-étale topology of Bhatt and Scholze (2015), where good behaviour of countable limits of epimorphisms is exactly what is needed.
\item \textbf{Higher topoi.} Replacing sets by homotopy types gives the $\infty$-topoi of Rezk, Toën, Vezzosi and Lurie. The definition is condition (ii) of Theorem~\ref{thm:giraud}: a left exact localisation of a category of presheaves, with an additional hypothesis of accessibility. The word is taken from the theory in Section~\ref{sec:algebra}.
\end{itemize}

\subsection{Further reading}

\paragraph{Introductions.}
\begin{itemize}
\item T.~Leinster, \emph{An informal introduction to topos theory}, 2011. About thirty pages.
\item S.~Mac Lane and I.~Moerdijk, \emph{Sheaves in Geometry and Logic}, Springer, 1992. The standard textbook. Chapters II, III, VII and VIII cover most of Sections \ref{sec:sheaves}, \ref{sec:topoi}, \ref{sec:sites} and \ref{sec:classifying} here.
\item G.~E.~Bredon, \emph{Sheaf Theory}, and R.~Godement, \emph{Topologie algébrique et théorie des faisceaux}. The two references he gives on 4~April.
\end{itemize}
\paragraph{Sources for the lectures.}
\begin{itemize}
\item M.~Artin, A.~Grothendieck and J.-L.~Verdier, \emph{Théorie des topos et cohomologie étale des schémas} (SGA~4), Springer Lecture Notes 269, 270, 305, 1972--73. Exposé~I on categories, II and III on sites, IV on topoi with the exercises he keeps mentioning, VI on coherent topoi, with an appendix by Deligne on the existence of points.
\item A.~Grothendieck, \emph{Sur quelques points d'algèbre homologique}, Tôhoku Math.\ J.\ 9, 1957.
\item J.~Giraud, \emph{Cohomologie non abélienne}, Springer, 1971. Stacks, and $H^2$.
\item M.~Hakim, \emph{Topos annelés et schémas relatifs}, Springer, 1972. Rings in topoi and the Zariski topos.
\item M.~Artin and B.~Mazur, \emph{Étale Homotopy}, Springer Lecture Notes 100, 1969.
\end{itemize}
\paragraph{On the material of the seminar.}
\begin{itemize}
\item F.~W.~Lawvere, \emph{Functorial Semantics of Algebraic Theories}, thesis, 1963.
\item P.~Gabriel and F.~Ulmer, \emph{Lokal präsentierbare Kategorien}, Springer Lecture Notes 221, 1971.
\item M.~Makkai and G.~Reyes, \emph{First Order Categorical Logic}, Springer Lecture Notes 611, 1977.
\item M.~Makkai and R.~Paré, \emph{Accessible Categories}, American Mathematical Society, 1989.
\item J.~Adámek and J.~Rosický, \emph{Locally Presentable and Accessible Categories}, Cambridge, 1994.
\item P.~T.~Johnstone, \emph{Sketches of an Elephant}, Oxford, 2002. The reference work. Part~D treats classifying topoi.
\item O.~Caramello, \emph{Theories, Sites, Toposes}, Oxford, 2018.
\end{itemize}
\paragraph{On the lectures themselves.}
\begin{itemize}
\item C.~McLarty, \emph{Grothendieck's 1973 topos lectures}, talk at the École normale supérieure, 3~May 2018 (video at \url{https://savoirs.ens.fr/expose.php?id=3414}).
\item Recordings on YouTube:\\ {\small\url{https://www.youtube.com/playlist?list=PLaN0giIDLe2uQarIt_OdX_8cmKE6L8b5D}.}\\ Original tapes by date: \url{https://csg.igrothendieck.org/multimedia/}.
\end{itemize}

\subsection{Hints for the exercises}
\begin{itemize}
\item \emph{Holomorphic functions} (Section~\ref{sec:alginside}). The stalk at a point is the ring of convergent power series in one variable. It is a domain, and a local coordinate is neither zero nor invertible in it. Both conditions can be tested on stalks.
\item \emph{$BG\to B(G/N)$} (Section~\ref{sec:local}). The inverse image regards a $G/N$-set as a $G$-set. To find its right adjoint, note that a $G$-map from such a set to $S$ lands in the elements fixed by $N$, and $G/N$ acts on these because $N$ is normal.
\item \emph{Subtopoi of $\Sh(S)$} (Section~\ref{sec:object}). Since $S$ is finite, each subtopos is determined by its points, and any set of points occurs. There are four: $\varnothing$, $\{0\}$, $\{1\}$ and $\{0,1\}$. These are the members of the list in Theorem~\ref{thm:subobj} that are contained in $\{0,1\}$, as they should be, because $\Sh(S)$ is itself a subtopos of $\cS[\mathbb O]$.
\item \emph{The Zariski topos} (Example~\ref{ex:zar}). See Section~\ref{sec:rings}. The empty covering of $\Spec 0$ gives the axiom $0\neq1$.
\end{itemize}

\subsection{Index of notation}
\begin{small}
\begin{tabular}{@{}ll@{\hspace{2.5em}}ll@{}}
$\Sh(X)$ & sheaves on $X$ (his $\Top(X)$) & $\hC$ & presheaves on $\cC$\\
$F_x$, $s_x$ & stalk, germ & $\sHom$ & internal Hom, or category of functors\\
$P(F)$ & power object & $e$, $\emptyset$ & final and initial object\\
$f^*$, $f_*$ & inverse and direct image & $f_!$, $f^!$ & further adjoints\\
$BG$ & topos of $G$-sets & $\Sh(X,G)$ & equivariant sheaves\\
$\cE/X$ & objects over $X$ & $\Homtop(\cE,\cF)$ & category of morphisms of topoi\\
$\Sh(\cC,J)$ & sheaves on a site & $L$, $a$ & one step, associated sheaf\\
$\Lex(\cR,\cC)$ & left exact functors & $\Ind$, $\Pro$ & filtering colimits, limits, freely added\\
$\Delta$ & a type of category & $T(\cC)$ & structures of kind $T$ in $\cC$\\
$P\times^GS$ & contracted product & $\cS[T]$ & classifying topos of $T$\\
\end{tabular}
\end{small}
\end{document}